\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{amssymb,microtype,booktabs,array,xcolor,graphicx}
\usepackage{hyperref}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{colorlinks=true,citecolor=citeblue,linkcolor=refred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdfdisplaydoctitle=true,
 pdftitle={Binomial translation and modular certificates for Sun's trinomial series for 1/pi},
 pdfauthor={Vedran Mendusic and Santiago Pineda Montoya}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\RR}{\mathcal R}
\newcommand{\Fh}[1]{F_{#1}}
\newcommand{\tc}{t_{\mathrm c}}
\newcommand{\sH}{\mathsf H}
\newcommand{\sT}{\mathsf T}
\newcommand{\sU}{\mathsf U}
\newcommand{\sff}{\mathsf f}
\newcommand{\cU}{\mathcal U}
\newcommand{\cW}{\mathcal W}
\newcommand{\conj}[1]{\overline{#1}}
\allowdisplaybreaks[1]
\title[Binomial translation and modular certificates]{Binomial translation and modular certificates for Sun's trinomial series for $1/\pi$}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address[V.~Men\dj{}u\v{s}i\'c]{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address[S.~Pineda Montoya]{Independent researcher, Medell\'in, Colombia}
\email[S.~Pineda Montoya]{sapinedamoscience@gmail.com}
\date{25 December 2026}
\begin{document}
\begin{abstract}
The Franel numbers $f_n=\sum_k\binom nk^3$ are the moments of a random variable $w$ with values in $[-1,8]$. Translating $w$ by $t$ replaces $f_n$ by its binomial transform $u_n(t)=\sum_k\binom nkt^{n-k}f_k$, and a simultaneous translation of the parameters of a generalized central trinomial coefficient $T_n(b,c)$ leaves the radicand of the relevant generating function unchanged. It is shown that the resulting series $S(t)=\sum_n(dn+e_0+e_1t)\,u_n(t)\,T_n(b_t,c)/m_t^{\,n}$, divided by an explicit square root, is an affine function of $t$ on a closed convex region of the complex plane, bounded by at most four lines, on which the series converges; outside this region it diverges, the exact exponential rate of the terms is determined, and the rate is smallest at the same point $t=-7/2$ for every choice of parameters. Fourteen families of series for $1/\pi$ follow. They contain the twenty-four series with Franel numbers and with the numbers $\sum_k\binom nk^2\binom{2k}k$ conjectured by Z.-W.~Sun and proved by Wang and Yang; two of the families are proved directly from a cubic transformation of the hypergeometric function, and each of the other twelve is determined by two published evaluations. In a second part, twenty-one series of Sun with the Zagier numbers $\sum_k\binom nk\binom{2k}k\binom{2n-2k}{n-k}$ are evaluated by explicit algebraic certificates on the modular curve $X_0(2)$. Two of Sun's series are obtained in this way without the two table entries of Wang and Yang whose printed coordinates differ from Sun's. Fourteen rapidly convergent series with a common integer sequence, fourteen companion series and the normalisation of fifty-four evaluations are recorded.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and main results}\label{s:intro}
The series for $1/\pi$ studied here were conjectured by Z.-W.~Sun in Sections~5--9 of \cite{Sun20}. Their summands are products of a linear weight, a member of one of five integer sequences of Ap\'ery type and a generalized central trinomial coefficient, and their sums are algebraic multiples of $1/\pi$. Wang and Yang \cite{WY22} proved series of this kind by means of bimodular forms; their tables contain Sun's fifty-four series, with two exceptions of a typographical nature that are described below. Two questions are answered here. The first is how the evaluations with the Franel numbers and with a closely related sequence are connected: they turn out to be the values at $t=0$ and $t=1$ of families that depend on a complex parameter $t$, and the dependence on $t$ is explicit. The second is how the constants for the series with the Zagier numbers can be obtained by a finite algebraic computation from two modular correspondences.

For complex numbers $b$ and $c$ the generalized central trinomial coefficient is the coefficient of $z^n$ in $(z^2+bz+c)^n$,
\begin{equation}\label{eq:T}
T_n(b,c)=[z^n](z^2+bz+c)^n=\sum_{i=0}^{\lfloor n/2\rfloor}\binom n{2i}\binom{2i}{i}\,b^{n-2i}c^{i}.
\end{equation}
The series in question have the shape
\begin{equation}\label{eq:shape}
\sum_{n=0}^{\infty}(dn+e)\,K_n\,\frac{T_n(b,c)}{m^n}=\frac{C}{\pi},
\end{equation}
in which $(K_n)$ is one of five sequences, among them the Zagier numbers $Z_n$, the Franel numbers $f_n$ and the numbers $g_n$,
\begin{equation}\label{eq:seq}
Z_n=\sum_{k=0}^n\binom nk\binom{2k}k\binom{2n-2k}{n-k},\qquad f_n=\sum_{k=0}^n\binom nk^3,\qquad g_n=\sum_{k=0}^n\binom nk^2\binom{2k}k .
\end{equation}
Throughout, radicals of positive numbers denote positive square roots.

\subsection{The translation principle}\label{ss:introA}
Let $x$ and $y$ be independent random variables that are uniformly distributed on the unit circle of $\C$, and let
\begin{equation}\label{eq:w}
w=(1+x)(1+y)\Bigl(1+\frac1{xy}\Bigr)=|1+x+xy|^2-1 ,
\end{equation}
a random variable with values in $[-1,8]$; expectations are denoted by $\E$. Then $\E[w^n]=f_n$ and $\E[(1+w)^n]=g_n$ (Lemma~\ref{l:moments}), so that the polynomials
\begin{equation}\label{eq:un}
u_n(t)=\sum_{k=0}^n\binom nk t^{n-k}f_k=\E\bigl[(w+t)^n\bigr]\qquad(t\in\C)
\end{equation}
interpolate between $u_n(0)=f_n$ and $u_n(1)=g_n$.

\begin{definition}\label{d:core}
A \emph{core} is a triple $(b,c,m)$ of real numbers with $c\neq0$, $m\neq0$ and $b^2\neq4c$. To a core are attached the numbers
\begin{equation}\label{eq:gamma}
\gamma=\frac{b^2-4c}{m},\qquad z_\pm=\frac{-b\pm2\sqrt c}{\gamma},
\end{equation}
where $\sqrt c=\ii\sqrt{|c|}$ if $c<0$, and for $t\in\C$ the translated parameters
\begin{equation}\label{eq:bt}
b_t=b+\gamma t,\qquad m_t=m+2bt+\gamma t^2=\gamma(t-z_+)(t-z_-),
\end{equation}
which satisfy $b_t^2-4c=\gamma m_t$. The core is \emph{admissible} if $|z_+|>8$ and $|z_-|>8$. A \emph{weight} is a triple $(d,e_0,e_1)$ of complex numbers with $d\neq0$; put $e(t)=e_0+e_1t$.
\end{definition}

For a core and a weight consider, for $t\in\C\setminus\{z_+,z_-\}$,
\begin{equation}\label{eq:St}
a_n(t)=\bigl(dn+e(t)\bigr)\,u_n(t)\,\frac{T_n(b_t,c)}{m_t^{\,n}},\qquad S(t)=\sum_{n=0}^{\infty}a_n(t),
\end{equation}
and the two functions
\begin{equation}\label{eq:r}
L(t)=\max\bigl\{|t-1|,\,|t+8|\bigr\},\qquad r(t)=\frac{L(t)}{\min\{|t-z_+|,\,|t-z_-|\}} .
\end{equation}
The core is admissible precisely when $r(0)<1$. Let $\RR=\{t\in\C:\ r(t)\le1\}$ and
\begin{equation}\label{eq:Q}
Q(w)=\Bigl(1+\frac w{z_+}\Bigr)\Bigl(1+\frac w{z_-}\Bigr)=1-\frac{2b}{m}\,w+\frac{\gamma}{m}\,w^2 ,
\end{equation}
a polynomial that is positive on $[-1,8]$ when the core is admissible.

\begin{mainthm}[Translation principle]\label{t:A}
Let $(b,c,m)$ be an admissible core and $(d,e_0,e_1)$ a weight.
\begin{enumerate}
\item[\textup{(i)}] For every $t\in\C\setminus\{z_+,z_-\}$ one has $\limsup_{n\to\infty}|a_n(t)|^{1/n}=r(t)$. The series $S(t)$ converges absolutely if $r(t)<1$, it converges but not absolutely if $r(t)=1$, and its terms are unbounded if $r(t)>1$.
\item[\textup{(ii)}] The set $\RR$ is closed and convex; it is the intersection of the four closed half-planes $\{t:\ |t-\epsilon|\le|t-z_\sigma|\}$, $\epsilon\in\{1,-8\}$, $\sigma\in\{+,-\}$, and it contains $0$ and $-7/2$ in its interior. The function $r$ has a unique global minimum on $\C\setminus\{z_\pm\}$; it is attained at $t=-7/2$, and
\begin{equation}\label{eq:rmin}
r\Bigl(-\frac72\Bigr)=\frac{9/2}{\min\{|z_++\frac72|,\,|z_-+\frac72|\}}<1 .
\end{equation}
\item[\textup{(iii)}] Let $\sqrt{m_t/m}$ denote the branch of the square root of $(1-t/z_+)(1-t/z_-)$ that is continuous on $\RR$ and equal to $1$ at $t=0$. Then, for every $t\in\RR$,
\begin{equation}\label{eq:affine}
S(t)=\sqrt{\frac{m_t}{m}}\;\Phi(t),\qquad \Phi(t)=\E\biggl[\frac{e(t)\,Q(w)-\frac d2\,(w+t)\,Q'(w)}{Q(w)^{3/2}}\biggr] .
\end{equation}
In particular $S(t)/\sqrt{m_t/m}$ is the restriction to $\RR$ of an affine function of $t$.
\end{enumerate}
\end{mainthm}

The point of \textup{(iii)} is that the expectation in \eqref{eq:affine} depends on $t$ only through the factors $e(t)$ and $w+t$: the polynomial $Q$ is the same for all $t$. Consequently two values of $S$ determine the whole family. Part~\textup{(ii)} says that no translation, real or complex, gives a faster series than the translation by $-7/2$, which centres the interval $[-1,8]$; the exponential rate \eqref{eq:rmin} is exact by~\textup{(i)}.

\subsection{Fourteen families}\label{ss:introB}
Table~\ref{tab:families} lists fourteen admissible cores with rational weights. For $c>0$ the points $z_\pm$ are real, and for a real number $t$ the condition $r(t)\le1$ is $\sgn(m)\,(t-t_*)\ge0$, where $t_*$ is the number in the column headed $t_*$ (Lemma~\ref{l:slice}); the same holds in the two rows with $c=-2$.

\begin{table}[ht]
\centering
\caption{The fourteen families of Theorem~\ref{t:B}. The parameter $c$ is $-2$ in rows $1$ and $2$ and $1$ in rows $3$--$14$; $\gamma=(b^2-4c)/m$. The last column gives the numbers of the series in \cite{Sun20} that are obtained at $t=0$ and at $t=1$.}\label{tab:families}
\smallskip
\footnotesize\setlength{\tabcolsep}{3.4pt}\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}rrrrrllrl@{}}
\toprule
$i$&$b$&$m$&$\gamma$&$d$&$e(t)$&$P(t)$&$t_*$&\cite{Sun20}\\
\midrule
$1$&$4$&$-48$&$-\tfrac{1}{2}$&$24$&$8+t$&$(32-5t)\sqrt{6}/36$&$1$&(6.1), (7.1)\\
$2$&$8$&$-288$&$-\tfrac{1}{4}$&$396$&$92+7t$&$(104-5t)/8$&$\tfrac{68}{5}$&(6.2), (7.2)\\
$3$&$8$&$480$&$\tfrac{1}{8}$&$420$&$68-5t$&$(184+5t)\sqrt{6}/36$&$-\tfrac{47}{2}$&(6.3), (7.4)\\
$4$&$47$&$441$&$5$&$315$&$-14-31t$&$(161+19t)\sqrt{5}/4$&$-4$&(6.4), (7.3)\\
$5$&$194$&$-2352$&$-16$&$9240$&$2576+493t$&$(224-26t)\sqrt{15}/9$&$2$&(6.5), (7.5)\\
$6$&$482$&$11616$&$20$&$3696$&$440-125t$&$(1496+79t)\sqrt{3}/90$&$-\tfrac{23}{2}$&(6.6), (7.6)\\
$7$&$898$&$11200$&$72$&$55440$&$1736-4013t$&$(1904+175t)/2$&$-\tfrac{103}{18}$&(6.7), (7.7)\\
$8$&$1454$&$-13552$&$-156$&$360360$&$105952+25061t$&$1540-217t$&$\tfrac{17}{26}$&(6.8)\\
$9$&$2114$&$101568$&$44$&$115920$&$14168-1991t$&$(184+5t)\sqrt{5}/2$&$-\tfrac{47}{2}$&(6.9), (7.8)\\
$10$&$2302$&$-105984$&$-50$&$94185$&$17014+1571t$&$(11360-335t)\sqrt{2}/128$&$19$&(6.10), (7.9)\\
$11$&$4354$&$-61952$&$-306$&$58905$&$15191+2863t$&$(3872-353t)\sqrt{14}/128$&$\tfrac{28}{9}$&(6.11), (7.10)\\
$12$&$16898$&$475904$&$600$&$240240$&$26312-7217t$&$(5824+251t)\sqrt{21}/108$&$-\tfrac{679}{50}$&(6.12), (7.12)\\
$13$&$9602$&$94080$&$980$&$79695$&$-14420-9178t$&$(43120+4697t)\sqrt{2}/64$&$-\tfrac{431}{98}$&(7.11)\\
$14$&$39202$&$453600$&$3388$&$720720$&$-24584-61645t$&$(4312+407t)/2$&$-\tfrac{1279}{242}$&--\\
\bottomrule
\end{tabular}
\end{table}

\begin{mainthm}[Fourteen families]\label{t:B}
Each row of Table~\textup{\ref{tab:families}} is an admissible core, and for every $t$ in its region $\RR$
\begin{equation}\label{eq:B}
\sum_{n=0}^{\infty}\bigl(dn+e(t)\bigr)\,u_n(t)\,\frac{T_n(b_t,c)}{m_t^{\,n}}=\frac{\sqrt{|m|}}{\pi}\,\sqrt{\frac{m_t}{m}}\;P(t).
\end{equation}
For real $t$ with $\sgn(m)(t-t_*)\ge0$ the right-hand side is $\sqrt{|m_t|}\,P(t)/\pi$; the convergence is absolute if $t\neq t_*$ and conditional at $t=t_*$, and for all other real $t$ with $m_t\ne0$ the series diverges. Rows $1$ and $2$ are proved without any published special value; each of the rows $3$--$14$ is deduced from Theorem~\textup{\ref{t:A}} and from two evaluations of Wang and Yang \cite{WY22}, which are listed in Table~\textup{\ref{tab:inputs}}.
\end{mainthm}

At $t=0$ and $t=1$ the fourteen families contain the twelve series (6.1)--(6.12) and the twelve series (7.1)--(7.12) of \cite{Sun20}, after an application of the homogeneity $T_n(kb,k^2c)=k^nT_n(b,c)$ and a rescaling of the weight (Proposition~\ref{p:sun24}). Sun's series (7.1) is the boundary point $t=t_*=1$ of the first family; it converges only conditionally (Remark~\ref{r:71}). The value $t=1$ lies outside the region of the eighth family, and the fourteenth family, which is determined by two further entries of \cite{WY22}, contains no series of \cite{Sun20}. An example with a third value of $t$ is the series obtained from row~$10$ at $t=16$,
\begin{equation}\label{eq:sixteen}
\sum_{n=0}^{\infty}(6279n+2810)\,\frac{T_n(1502,1)}{(-45120)^n}\sum_{k=0}^n\binom nk16^{\,n-k}f_k=\frac{25\sqrt{1410}}{\pi}.
\end{equation}

\subsection{Certificates for the Zagier numbers}\label{ss:introC}
The series of \cite{Sun20} with the numbers $Z_n$ and with $c=1$ are (5.4)--(5.24); their parameters are in Table~\ref{tab:Z}.

\begin{mainthm}[Twenty-one certificates]\label{t:C}
For each of the twenty-one rows \textup{(5.4)--(5.24)} of Table~\textup{\ref{tab:Z}},
\begin{equation}\label{eq:C}
\sum_{n=0}^{\infty}(dn+e)\,Z_n\,\frac{T_n(b,1)}{m^n}=\frac C\pi .
\end{equation}
The proof consists of the product formula of Lemma~\textup{\ref{l:fold}}, of the criterion of Lemma~\textup{\ref{l:crit}} and of a finite computation with two modular equations of the odd prime degrees $(N_1,N_2)$ listed in the table; it uses no entry of \cite{WY22}.
\end{mainthm}

Two of Sun's series deserve a separate statement, because the corresponding entries of \cite{WY22} are printed with a second coordinate that differs from Sun's (Proposition~\ref{p:misprints}).

\begin{corollary}\label{c:two}
The series \textup{(5.21)} and \textup{(7.9)} of \cite{Sun20} hold:
\begin{align}
\sum_{n=0}^{\infty}(62985n+11363)\,Z_n\,\frac{T_n(5474,1)}{(-394272)^n}&=\frac{7659\sqrt{10}}{\pi},\label{eq:521}\\
\sum_{n=0}^{\infty}(299n+59)\,g_n\,\frac{T_n(2252,1)}{(-101430)^n}&=\frac{735\sqrt{115}}{64\,\pi}.\label{eq:79}
\end{align}
The first is a case of Theorem~\textup{\ref{t:C}}. The second is the member $t=1$ of row~$10$ of Theorem~\textup{\ref{t:B}}, which is determined by the two entries of \cite{WY22} for $t=0$ and $t=-8$.
\end{corollary}

\subsection{A common centred sequence}\label{ss:introD}
By Theorem~\ref{t:A}\,(ii) the best member of each family is the one with $t=-7/2$. All fourteen involve the same integer sequence
\begin{equation}\label{eq:Hn}
H_n=2^n\,u_n\Bigl(-\frac72\Bigr)=\sum_{k=0}^n\binom nk(-7)^{n-k}\,2^kf_k=\E\bigl[(2w-7)^n\bigr],\qquad |H_n|\le9^n,
\end{equation}
which starts $1,-3,33,-147,1665,-8163$ and satisfies a four-term recurrence (Lemma~\ref{l:H}).

\begin{corollary}[Centred series]\label{c:centred}
For each row of Table~\textup{\ref{tab:centred}},
\begin{equation}\label{eq:centred}
\sum_{n=0}^{\infty}(\mathsf d\,n+\mathsf e)\,H_n\,\frac{T_n(\mathsf b,\mathsf c)}{\mathsf m^n}=\frac{\mathsf C}{\pi},
\end{equation}
the convergence is absolute, and the terms satisfy $\limsup_n|\,\cdot\,|^{1/n}=\varrho$ with the number $\varrho$ of the last column. For instance
\begin{align}
\sum_{n=0}^{\infty}(20930n+2559)\,H_n\,\frac{T_n(2477,1)}{(-245421)^n}&=\frac{8355\sqrt{27269}}{128\,\pi}\qquad\bigl(\varrho=\tfrac1{11}\bigr),\label{eq:c10}\\
\sum_{n=0}^{\infty}(22880n+6069)\,H_n\,\frac{T_n(27344,1)}{441378^n}&=\frac{275\sqrt{24521}}{2\,\pi}\qquad\bigl(\varrho=\tfrac{121}{217}\bigr).\label{eq:c14}
\end{align}
\end{corollary}

Further consequences are the fourteen companion series of Corollary~\ref{c:companions}, in which the weight is linear in the inner summation index of~\eqref{eq:T}, and the normalisation of all fifty-four evaluations of \cite[Sections~5--9]{Sun20} in Section~\ref{s:54}; there it is also observed that the lower limit of summation printed in (5.1) of \cite{Sun20} must be $0$ (Remark~\ref{r:51}).

\subsection{Earlier work}\label{ss:earlier}
The series \eqref{eq:shape} were found by Sun through congruences \cite{Sun20}; he remarked that a theorem of Wan and Zudilin might be helpful for some of them. The first families of his series with trinomial coefficients were proved by Chan, Wan and Zudilin \cite{CWZ13} with the help of generating functions of Legendre polynomials that go back to Brafman; Wan and Zudilin \cite{WZ12} extended Brafman's generating functions to Ap\'ery-like sequences, and the product formulas of Sections~\ref{s:cubic} and~\ref{s:fold} are instances of \cite[Theorem~1]{WZ12}. Wang and Yang \cite{WY22} interpreted the two-variable series as bimodular forms and evaluated them at pairs of CM points; their Tables~2--7 contain the evaluations of Sun's Sections~5--9, and their Remark~9 and Theorem~2 describe the companion series. The sequences $f_n$, $g_n$, $u_n(-8)$ and $Z_n$ are four of the six sporadic Ap\'ery-like sequences of Zagier \cite{Zag09}; the recurrence for $f_n$ is due to Franel \cite{Fra94}. The random variable $\sqrt{1+w}$ is the distance travelled by a uniform random walk with three unit steps in the plane, whose density was studied by Borwein, Straub, Wan and Zudilin \cite{BSWZ12}.

With respect to these works the following is new, to the best of the authors' knowledge: the observation that the translation $w\mapsto w+t$ preserves the radicand, and with it Theorem~\ref{t:A}, in particular the description of the exact region of convergence in the complex plane and the optimality of $t=-7/2$; the organisation of the entries of Tables~2--4 of \cite{WY22} into translation classes (Remark~\ref{r:classes}) and the fourteen families with their centred and companion series; the direct proof of the two families with $c=-2$; and the certificates of Theorem~\ref{t:C}, which give an elementary route, through two classical modular equations, to twenty-one constants. No new modular evaluation is claimed for the rows $3$--$14$ of Theorem~\ref{t:B}: there the special values are those of \cite{WY22}.

The anonymous public collection \cite{Atlas}, whose notes were added between 20 and 23 December 2026, contains two notes on the base series of two of the families: \texttt{sun\_franel\_zh.md} derives the twelve series of \cite[Conjecture~6.1]{Sun20} with Franel numbers, and \texttt{sun\_zagier\_zh.md} twenty-four series of \cite[Conjecture~5.1]{Sun20} with the numbers $Z_n$, from rational curves on real integrals and without modular forms. As far as the authors can see, these notes do not contain the translation of Theorem~\ref{t:A} or the companion series.

\subsection{Method of proof}\label{ss:method}
The dependencies between the results are shown in Figure~\ref{fig:dep}. Theorem~\ref{t:A} rests on three elementary facts: the moment representation \eqref{eq:un}, the representation of $T_n(b_t,c)$ as the $n$-th moment of $b_t+2\sqrt c\cos\varphi$ for a uniform angle $\varphi$, and the identity
\begin{equation}\label{eq:key}
m_t-2b_t(w+t)+\gamma(w+t)^2=m-2bw+\gamma w^2=m\,Q(w),
\end{equation}
which says that the radicand of the generating function of $T_n(b_t,c)$, evaluated at $(w+t)/m_t$, does not depend on $t$ up to the factor $m_t$. The exact rate in part~\textup{(i)} requires the asymptotic behaviour of $u_n(t)$ for complex $t$; it follows from the values of the density of $w$ at the two end points of $[-1,8]$, which are computed from the two kinds of critical points of the map $(x,y)\mapsto w$ on the torus (Lemma~\ref{l:density}). Part~\textup{(ii)} is an inequality between distances in the plane.

\begin{figure}[ht]
\centering
\includegraphics[width=0.97\textwidth]{figures/dependencies.pdf}
\caption{Dependencies between the results. Boxes with a thick frame are the main theorems; dashed boxes are verified by the accompanying programs in exact arithmetic; the shaded box is the external input.}\label{fig:dep}
\end{figure}

For the rows $3$--$14$ of Theorem~\ref{t:B} two members of each family are entries of the tables of \cite{WY22}, and the affine law \eqref{eq:affine} gives all the others. For the rows $1$ and $2$ the expectation in \eqref{eq:affine} is evaluated in closed form: a product formula expresses $\E[Q(w)^{-1/2}]$ through two values of ${}_2F_1(\frac13,\frac23;1;\cdot)$, a cubic transformation relates these values in two different ways, and the Wronskian of the hypergeometric equation produces $1/\pi$. Theorem~\ref{t:C} follows the same pattern with ${}_2F_1(\frac14,\frac34;1;\cdot)$: the product formula of Lemma~\ref{l:fold}, two modular equations on $X_0(2)$ that relate the two arguments to a third one and to its complement, and the Wronskian. In each of the twenty-one cases the hypotheses of the criterion (Lemma~\ref{l:crit}) are polynomial identities and inequalities between explicit algebraic numbers.

\subsection{Organisation and conventions}\label{ss:org}
Section~\ref{s:moments} contains the moment representations, the densities at the end points and the asymptotic formula for $u_n(t)$. Theorem~\ref{t:A} is proved in Section~\ref{s:proofA}. Section~\ref{s:families} determines the rows $3$--$14$ of Theorem~\ref{t:B} and contains the derivative identity, the companion series and the translation classes. Section~\ref{s:cubic} proves the rows $1$ and $2$. Section~\ref{s:centred} treats the centred sequence. Sections~\ref{s:fold} and~\ref{s:modular} prove Theorem~\ref{t:C}, and Section~\ref{s:54} records the fifty-four evaluations. The computations are described in Section~\ref{s:code}.

Numbers of the form (5.21) refer to the equations of \cite{Sun20}, in the numbering of the arXiv version~10. Tables and rows of \cite{WY22} are those of the arXiv version~2, and rows are counted from one, without the header. For a complex number $s$ the function $\Fh{s}(u)={}_2F_1(s,1-s;1;u)$ is the solution of
\begin{equation}\label{eq:gauss}
u(1-u)\,F''+(1-2u)\,F'-s(1-s)\,F=0
\end{equation}
that is holomorphic at $u=0$ with value $1$; it is holomorphic on $\C\setminus[1,\infty)$. The symbols $x$, $y$, $w$ of \eqref{eq:w} keep their meaning in Sections~\ref{s:moments}--\ref{s:centred}; from Section~\ref{s:fold} on, $x$ and $y$ denote two real numbers in $(0,1)$.

\section{Moments, end-point densities and the trinomial factor}\label{s:moments}
This section collects the facts about the two factors $u_n(t)$ and $T_n(b_t,c)$ of the summand \eqref{eq:St} on which everything else depends. Write $x=\ee^{\ii\theta_1}$ and $xy=\ee^{\ii\theta_2}$; then $\theta_1$ and $\theta_2$ are independent and uniformly distributed on $\R/2\pi\Z$, and by \eqref{eq:w}
\begin{equation}\label{eq:W}
1+w=\bigl|1+\ee^{\ii\theta_1}+\ee^{\ii\theta_2}\bigr|^2=3+2\cos\theta_1+2\cos\theta_2+2\cos(\theta_1-\theta_2).
\end{equation}

\begin{lemma}[Moments]\label{l:moments}
The two expressions for $w$ in \eqref{eq:w} agree, $-1\le w\le8$, and for all $n\ge0$ and $t\in\C$
\[
\E[w^n]=f_n,\qquad \E[(1+w)^n]=g_n,\qquad \E[(w+t)^n]=u_n(t).
\]
\end{lemma}
\begin{proof}
For $|x|=|y|=1$ one has $|1+x+xy|^2=(1+x+xy)(1+x^{-1}+(xy)^{-1})=3+x+x^{-1}+y+y^{-1}+xy+(xy)^{-1}$, and $(1+x)(1+y)(1+(xy)^{-1})$ is the same sum with $2$ in place of $3$. Since $0\le|1+x+xy|\le3$, the values of $w$ lie in $[-1,8]$. The expectation of a Laurent polynomial in $x,y$ is its constant term. The constant term of $(1+x)^n(1+y)^n(1+(xy)^{-1})^n$ is $\sum_k\binom nk[x^ky^k](1+x)^n(1+y)^n=\sum_k\binom nk^3=f_n$. The constant term of $(1+x+xy)^n(1+x^{-1}+(xy)^{-1})^n$ is the sum of the squares of the coefficients of $(1+x+xy)^n$, that is
\[
\sum_{i+j+k=n}\Bigl(\frac{n!}{i!\,j!\,k!}\Bigr)^2=\sum_{k=0}^n\binom nk^2\sum_{i+j=n-k}\binom{n-k}{i}^2=\sum_{k=0}^n\binom nk^2\binom{2n-2k}{n-k}=g_n .
\]
The last formula follows from the binomial theorem and the first.
\end{proof}

The next lemma describes the law of $w$ near the two end points of $[-1,8]$. The maximum of $w$ is attained at one point of the torus and the minimum at two; all three are nondegenerate, and this makes the density continuous up to the end points, with different values.

\begin{lemma}[End-point densities]\label{l:density}
There are numbers $\eta\in(0,1]$ and $C_0>0$ and a function $g$ on $[-1,-1+\eta]\cup[8-\eta,8]$ such that the law of $w$, restricted to this set, has density $g$, and
\begin{align*}
\Bigl|\,g(s)-\frac1{\pi\sqrt3}\Bigr|&\le C_0\,(s+1)&&(-1\le s\le-1+\eta),\\
\Bigl|\,g(s)-\frac1{4\pi\sqrt3}\Bigr|&\le C_0\,(8-s)&&(8-\eta\le s\le8).
\end{align*}
\end{lemma}
\begin{proof}
Let $W(\theta)=2+2\cos\theta_1+2\cos\theta_2+2\cos(\theta_1-\theta_2)$ on the torus $(\R/2\pi\Z)^2$ with the normalised Haar measure $\dd\theta_1\dd\theta_2/(4\pi^2)$, so that $w=W(\theta)$ by \eqref{eq:W}.

\emph{The end point $8$.} The equality $W=8$ means $|1+\ee^{\ii\theta_1}+\ee^{\ii\theta_2}|=3$, that is $\theta_1=\theta_2=0$. Near this point $8-W=2(1-\cos\theta_1)+2(1-\cos\theta_2)+2(1-\cos(\theta_1-\theta_2))$ is a real-analytic function with a nondegenerate minimum; its quadratic part is $\theta_1^2+\theta_2^2+(\theta_1-\theta_2)^2$, a quadratic form of determinant $3$. By the Morse lemma there is a diffeomorphism $\xi=\xi(\theta)$ from a neighbourhood $N_0$ of the origin onto a disc $\{|\xi|<\varrho_0\}\subset\R^2$ with $8-W=|\xi|^2$, and the Jacobian $\mathcal J(\xi)=|\det(\partial\theta/\partial\xi)|$ is smooth with $\mathcal J(0)=1/\sqrt3$. For a bounded function $\psi$ supported in $(8-\varrho_0^2,8]$, polar coordinates $\xi=\sqrt\rho\,\ee^{\ii\alpha}$ give
\[
\frac1{4\pi^2}\int_{N_0}\psi(W(\theta))\,\dd\theta=\frac1{4\pi^2}\int_0^{\varrho_0^2}\psi(8-\rho)\,\Bigl(\frac12\int_0^{2\pi}\mathcal J\bigl(\sqrt\rho\,\ee^{\ii\alpha}\bigr)\,\dd\alpha\Bigr)\dd\rho .
\]
Since $\mathcal J(\xi)=\mathcal J(0)+\nabla\mathcal J(0)\cdot\xi+O(|\xi|^2)$ and the linear term has mean zero on circles, the inner integral is $2\pi\mathcal J(0)+O(\rho)$. Outside $N_0$ the continuous function $W$ is bounded away from $8$. Hence, for small $\eta$, the law of $w$ on $[8-\eta,8]$ has the density $g(8-\rho)=\mathcal J(0)/(4\pi)+O(\rho)=1/(4\pi\sqrt3)+O(\rho)$.

\emph{The end point $-1$.} The equality $W=-1$ means $1+\ee^{\ii\theta_1}+\ee^{\ii\theta_2}=0$, which holds exactly at the two points $(\theta_1,\theta_2)=(2\pi/3,4\pi/3)$ and $(4\pi/3,2\pi/3)$. The map $\Psi(\theta)=1+\ee^{\ii\theta_1}+\ee^{\ii\theta_2}$ into $\C=\R^2$ has Jacobian determinant $\Ima\bigl(\conj{\partial_{\theta_1}\Psi}\,\partial_{\theta_2}\Psi\bigr)=\sin(\theta_2-\theta_1)$, which equals $\pm\sqrt3/2$ at these points. Hence $\Psi$ is a diffeomorphism from a neighbourhood of each of them onto a disc around $0$, with $1+W=|\Psi|^2$ and with inverse Jacobian $2/\sqrt3$ at the centre. The computation above, applied to the two neighbourhoods with $\xi=\Psi(\theta)$, gives the density $g(-1+\rho)=2\cdot(2/\sqrt3)/(4\pi)+O(\rho)=1/(\pi\sqrt3)+O(\rho)$ on $[-1,-1+\eta]$.
\end{proof}

\begin{remark}\label{r:walk}
The variable $\sqrt{1+w}$ is the distance from the origin after three unit steps in uniformly random directions. The values of Lemma~\ref{l:density} agree with the behaviour of the density $p_3$ of this distance at $0$ and at $3$ given in \cite[Section~3]{BSWZ12}, through $g(s)=p_3(\sqrt{1+s})/(2\sqrt{1+s})$.
\end{remark}

\begin{lemma}[Asymptotic behaviour of $u_n(t)$]\label{l:asymp}
Let $t\in\C$ and $L=L(t)$. Then, as $n\to\infty$,
\begin{equation}\label{eq:asymp}
u_n(t)=\frac{(t+8)^{n+1}-4\,(t-1)^{n+1}}{4\pi\sqrt3\,(n+1)}+O_t\Bigl(\frac{L^n}{n^2}\Bigr),\qquad \E\bigl[|w+t|^n\bigr]=O_t\Bigl(\frac{L^n}{n}\Bigr).
\end{equation}
Moreover there are $c_t>0$ and $n_t$ such that $|u_n(t)|\ge c_t\,L^n/n$ for all $n\ge n_t$.
\end{lemma}
\begin{proof}
Let $\eta$, $C_0$ and $g$ be as in Lemma~\ref{l:density}. For real $s$ the function $s\mapsto|t+s|^2$ is a strictly convex quadratic polynomial; on $[-1,8]$ it attains its maximum $L^2$ only at end points, so there is $\kappa<1$, depending on $t$ and $\eta$, with $|t+s|\le\kappa L$ on $[-1+\eta,8-\eta]$, and with $|t+s|\le\kappa L$ on the whole of $[8-\eta,8]$ if $|t+8|<L$ and on $[-1,-1+\eta]$ if $|t-1|<L$. The contribution of the middle interval to either expectation in \eqref{eq:asymp} is therefore $O((\kappa L)^n)$.

Consider the interval $[8-\eta,8]$. If $|t+8|<L$, its contribution and the term $(t+8)^{n+1}/(n+1)$ are both $O((\kappa L)^n)$. Let $|t+8|=L$. Then $|t+8|^2-|t-1|^2=18\Rea t+63\ge0$, hence $\Rea(t+8)\ge9/2$, and for $0\le v\le\eta\le1$
\[
|t+8-v|^2=L^2-2v\Rea(t+8)+v^2\le L^2-8v,\qquad |t+8-v|^n\le L^n\ee^{-4nv/L^2}.
\]
Write $g(s)=g(8)+(8-s)g_1(s)$ with $|g_1|\le C_0$. Then
\begin{gather*}
\int_{8-\eta}^{8}(t+s)^ng(s)\,\dd s=g(8)\,\frac{(t+8)^{n+1}-(t+8-\eta)^{n+1}}{n+1}+R_n,\\
|R_n|\le C_0L^n\!\int_0^\infty\! v\,\ee^{-4nv/L^2}\dd v=\frac{C_0L^{n+4}}{16\,n^2},
\end{gather*}
and $|t+8-\eta|\le L\ee^{-4\eta/L^2}$. Thus the interval contributes $g(8)(t+8)^{n+1}/(n+1)+O(L^n/n^2)$, and, with absolute values, at most $(g(8)+C_0)L^n\int_0^\infty\ee^{-4nv/L^2}\dd v=O(L^n/n)$. The interval $[-1,-1+\eta]$ is treated in the same way: if $|t-1|=L$, then $\Rea(t-1)\le-9/2$ and $|t-1+v|^2\le L^2-8v$, and the contribution is $-g(-1)(t-1)^{n+1}/(n+1)+O(L^n/n^2)$. Since $g(8)=1/(4\pi\sqrt3)$ and $g(-1)=4g(8)$, this proves \eqref{eq:asymp}.

For the lower bound, let $\kappa'=\min(|t+8|,|t-1|)/L\le1$. If $|t+8|>|t-1|$, the numerator of \eqref{eq:asymp} has modulus at least $L^{n+1}(1-4\kappa'^{\,n+1})$; if $|t-1|>|t+8|$, at least $L^{n+1}(4-\kappa'^{\,n+1})$; and if the two moduli are equal, at least $4L^{n+1}-L^{n+1}=3L^{n+1}$. In each case the modulus is at least $L^{n+1}/2$ for large $n$, and the error term in \eqref{eq:asymp} is of smaller order.
\end{proof}

The next lemma gives the corresponding statements for the trinomial factor; the role of the two end points is played by the two numbers $b\pm2\sqrt c$.

\begin{lemma}[The trinomial factor]\label{l:trinomial}
Let $b,c\in\C$, let $\sqrt c$ be a square root of $c$ and put $\beta_\pm=b\pm2\sqrt c$. For a uniform angle $\varphi$,
\begin{equation}\label{eq:Tavg}
T_n(b,c)=\E\bigl[(b+2\sqrt c\cos\varphi)^n\bigr],\qquad \sum_{n=0}^{\infty}T_n(b,c)\,\zeta^n=\bigl((1-\beta_+\zeta)(1-\beta_-\zeta)\bigr)^{-1/2}
\end{equation}
for $|\zeta|\max|\beta_\pm|<1$, with the branch that is $1$ at $\zeta=0$. Suppose that $c\ne0$ and $\beta_\pm\ne0$, and let $M=\max|\beta_\pm|$. Then
\begin{equation}\label{eq:Tgrowth}
\limsup_{n\to\infty}|T_n(b,c)|^{1/n}=M,\qquad \sum_{n=0}^\infty\frac{|T_n(b,c)|}{M^n}=\infty,\qquad \E\bigl[|b+2\sqrt c\cos\varphi|^n\bigr]\le\frac{\sqrt\pi\,M}{2\sqrt{|c|}}\cdot\frac{M^n}{\sqrt n}.
\end{equation}
\end{lemma}
\begin{proof}
The number $T_n(b,c)$ is the constant term of $(z+b+c/z)^n$, and on the circle $z=\sqrt c\,\ee^{\ii\varphi}$ one has $z+c/z=2\sqrt c\cos\varphi$; this is the first formula. For complex $A,B$ with $|B|<|A|$, expansion in powers of $B$ gives $\E[(A-B\cos\varphi)^{-1}]=\sum_j\binom{2j}j(B/2)^{2j}A^{-2j-1}=(A^2-B^2)^{-1/2}$. With $A=1-b\zeta$ and $B=2\sqrt c\,\zeta$ this is the generating function, since $A^2-B^2=(1-\beta_+\zeta)(1-\beta_-\zeta)$.

Under the additional hypotheses the two points $1/\beta_\pm$ are distinct, the generating function is holomorphic in the disc $|\zeta|<1/M$ and it is unbounded near a point $1/\beta_\sigma$ with $|\beta_\sigma|=M$. Hence its radius of convergence is exactly $1/M$, which is the first statement of \eqref{eq:Tgrowth}, and the series $\sum|T_n|M^{-n}$ cannot converge, because the function would then be bounded on the disc. For the third statement let $h(s)=|b+2\sqrt cs|^2$ for $s\in[-1,1]$. This is a convex quadratic polynomial with $h(\pm1)\le M^2$ and, by the parallelogram identity, $h(0)=|b|^2=\frac12(h(1)+h(-1))-4|c|\le M^2-4|c|$. Convexity on $[0,1]$ and on $[-1,0]$ gives $h(s)\le M^2-4|c|(1-|s|)$. For $s=\cos\varphi$ and $\psi$ the distance from $\varphi$ to $\pi\Z$ one has $1-|\cos\varphi|=1-\cos\psi\ge2\psi^2/\pi^2$, so $|b+2\sqrt c\cos\varphi|^n\le M^n\exp(-4|c|n\psi^2/(\pi^2M^2))$, and the integral of the Gaussian over $\psi\in[0,\pi/2]$, taken four times and divided by $2\pi$, is at most $\sqrt\pi M/(2\sqrt{|c|n})$.
\end{proof}

\section{Proof of the translation principle}\label{s:proofA}
Throughout this section $(b,c,m)$ is an admissible core and $(d,e_0,e_1)$ a weight. The proof of Theorem~\ref{t:A} is divided into four steps: the geometry of the function $r$, the convergence of the series as an expectation, the exact rate, and the evaluation of the expectation.

\subsection{The function \texorpdfstring{$r$}{r} and the region \texorpdfstring{$\RR$}{R}}\label{ss:region}
By \eqref{eq:gamma} and \eqref{eq:bt}, $\gamma z_+z_-=m$ and $\gamma(z_++z_-)=-2b$, so that
\begin{equation}\label{eq:factors}
\begin{gathered}
m_t=\gamma(t-z_+)(t-z_-),\qquad b_t+2\sqrt c=\gamma(t-z_-),\qquad b_t-2\sqrt c=\gamma(t-z_+),\\
m\,Q(w)=m-2bw+\gamma w^2 .
\end{gathered}
\end{equation}
The points $z_\pm$ are real if $c>0$ and complex conjugate if $c<0$. In both cases $Q(w)>0$ for $-1\le w\le8$: the two factors of \eqref{eq:Q} are positive in the first case and complex conjugate and nonzero in the second, because $|w|\le8<|z_\pm|$. For $t\ne z_\pm$ put
\begin{equation}\label{eq:M}
M(t)=\max\bigl\{|b_t+2\sqrt c|,\,|b_t-2\sqrt c|\bigr\}=|\gamma|\max\{|t-z_+|,|t-z_-|\},\qquad \frac{L(t)\,M(t)}{|m_t|}=r(t).
\end{equation}

\begin{proof}[Proof of Theorem~\textup{\ref{t:A}\,(ii)}]
The inequality $r(t)\le1$ means $|t-\epsilon|\le|t-z_\sigma|$ for $\epsilon\in\{1,-8\}$ and $\sigma\in\{+,-\}$. Each of these four conditions defines the closed half-plane of the points that are at least as close to $\epsilon$ as to $z_\sigma\ne\epsilon$. Hence $\RR$ is closed and convex. The function $r$ is continuous on $\C\setminus\{z_\pm\}$ and tends to infinity at $z_\pm$, so $\{r<1\}$ is an open subset of $\RR$; it contains $0$ by admissibility, and it contains $-7/2$ by \eqref{eq:rmin}, which is proved now.

Put $h=9/2$, $y=t+7/2$ and $a=\min_\pm|z_\pm+7/2|$. Since $|z_\pm|>8$, one has $a>8-7/2=h$. As $t-1=y-h$ and $t+8=y+h$,
\[
L(t)^2=|y|^2+h^2+2h\,|\Rea y| .
\]
If $z_\pm$ are real, let $z_*$ be the one closest to $-7/2$; then $|t-z_*|^2=|y|^2+a^2-2(z_*+\frac72)\Rea y\le|y|^2+a^2+2a|\Rea y|$. If $z_\pm=p\pm\ii q$ are not real, the smaller of the two squared distances is at most their mean, $\frac12\sum_\pm|t-z_\pm|^2=|y|^2-2(p+\frac72)\Rea y+a^2\le|y|^2+a^2+2a|\Rea y|$. In both cases
\[
a^2L(t)^2-h^2\min_\pm|t-z_\pm|^2\ \ge\ (a^2-h^2)\,|y|^2+2ah(a-h)\,|\Rea y|\ \ge0,
\]
with equality only for $y=0$. Therefore $r(t)\ge h/a$, with equality exactly at $t=-7/2$, and $r(-7/2)=h/a<1$.
\end{proof}

For real $t$ the region is a half-line in all cases that occur in Table~\ref{tab:families}.

\begin{lemma}[Real slices]\label{l:slice}
\textup{(a)} Let $c>0$ and $b>2\sqrt c$, and put $A=|m|/(b+2\sqrt c)$. Then $A=\min|z_\pm|>8$ and
\[
\RR\cap\R=\{t\in\R:\ \sgn(m)\,(t-t_*)\ge0\},\qquad t_*=\begin{cases}(1-A)/2&\text{if }m>0,\\ (A-8)/2&\text{if }m<0.\end{cases}
\]
\textup{(b)} Let $c<0$ and suppose that $p=\Rea z_\pm=-b/\gamma>1$. Then $\RR\cap\R=(-\infty,t_*]$ with
\[
t_*=\min\Bigl\{\frac{|z_+|^2-1}{2(p-1)},\ \frac{|z_+|^2-64}{2(p+8)}\Bigr\}.
\]
\textup{(c)} In both cases $m_t/m>0$ and $\sqrt{m_t/m}>0$ for $t\in\RR\cap\R$, so that $\sqrt{|m|}\sqrt{m_t/m}=\sqrt{|m_t|}$.
\end{lemma}
\begin{proof}
(a) Here $\gamma$ has the sign of $m$ and $z_\pm=-(b\mp2\sqrt c)/\gamma$ are real with the sign of $-m$; the one of smaller modulus is $z_+$, and $|z_+|=(b-2\sqrt c)/|\gamma|=|m|/(b+2\sqrt c)$. If $m>0$, then $z_-<z_+=-A<-8$, each condition $|t-\epsilon|\le|t-z_\sigma|$ reads $t\ge(\epsilon+z_\sigma)/2$, and the largest of the four bounds is $(1-A)/2$. If $m<0$, then $8<A=z_+<z_-$, the conditions read $t\le(\epsilon+z_\sigma)/2$, and the smallest bound is $(A-8)/2$.

(b) For real $t$ and $z_\pm=p\pm\ii q$ the condition $(t-\epsilon)^2\le(t-p)^2+q^2$ is $2(p-\epsilon)t\le|z_+|^2-\epsilon^2$, and $p-\epsilon>0$ for $\epsilon\in\{1,-8\}$.

(c) The function $m_t/m=(1-t/z_+)(1-t/z_-)$ is real on $\R$, equal to $1$ at $t=0$ and without zeros on the interval $\RR\cap\R$, which contains $0$.
\end{proof}

\subsection{The series as an expectation}\label{ss:expect}
Let $\varphi$ be a uniform angle that is independent of $w$, and for $t\ne z_\pm$ let
\begin{equation}\label{eq:V}
V=V_t(w,\varphi)=\frac{(w+t)\,(b_t+2\sqrt c\cos\varphi)}{m_t}.
\end{equation}
By Lemmas~\ref{l:moments} and~\ref{l:trinomial} and by independence, $a_n(t)=(dn+e(t))\,\E[V^n]$. The supremum of $|V|$ over $w\in[-1,8]$ and $\varphi$ is $L(t)M(t)/|m_t|=r(t)$, because the modulus of $w+t$ is largest at an end point of $[-1,8]$ and that of $b_t+2\sqrt cs$, $s\in[-1,1]$, at $s=\pm1$.

\begin{lemma}\label{l:expect}
Let $t\in\RR$. Then $V\neq1$ for all $(w,\varphi)\in[-1,8]\times\R$, there is $C_t$ with $\E[|V|^n]\le C_t\,r(t)^n\,n^{-3/2}$ for $n\ge1$, the series $S(t)$ converges, and
\begin{equation}\label{eq:SV}
S(t)=\E\Bigl[\frac{e(t)}{1-V}+\frac{d\,V}{(1-V)^2}\Bigr].
\end{equation}
\end{lemma}
\begin{proof}
Since $|V|\le r(t)\le1$, the equality $V=1$ would require $|V|=1$, hence $\cos\varphi=\sigma\in\{1,-1\}$. By \eqref{eq:factors}, $V=(w+t)/(t-z_\sigma)$ at such a point, and $V=1$ would give $w=-z_\sigma$, which is impossible because $|w|\le8<|z_\sigma|$. By compactness there is $\delta>0$ with $|1-V|\ge\delta$ for all $(w,\varphi)$. By independence, Lemma~\ref{l:asymp} and \eqref{eq:Tgrowth},
\[
\E[|V|^n]=\frac{\E[|w+t|^n]\;\E[|b_t+2\sqrt c\cos\varphi|^n]}{|m_t|^n}\le C_t\,\frac{L(t)^nM(t)^n}{|m_t|^n\,n^{3/2}}=C_t\,\frac{r(t)^n}{n^{3/2}} .
\]
For $N\ge1$ the identity $\sum_{n<N}(dn+e)V^n=e\frac{1-V^N}{1-V}+d\,\frac{V-NV^N+(N-1)V^{N+1}}{(1-V)^2}$ shows that the difference between the partial sum and the integrand of \eqref{eq:SV} is bounded by $(|e(t)|/\delta+2N|d|/\delta^2)\,|V|^N$. Its expectation is $O(N\cdot N^{-3/2})$ and tends to zero.
\end{proof}

\subsection{The exact rate}\label{ss:rate}
\begin{proof}[Proof of Theorem~\textup{\ref{t:A}\,(i)}]
Let $t\ne z_\pm$. By \eqref{eq:factors} the numbers $b_t\pm2\sqrt c$ are nonzero, so Lemma~\ref{l:trinomial} applies to $T_n(b_t,c)$ with $M=M(t)$. By Lemma~\ref{l:asymp} there are positive constants with $c_tL^n/n\le|u_n(t)|\le L^n$ for large $n$, where $L=L(t)\ge9/2$, and $|dn+e(t)|^{1/n}\to1$. Therefore
\[
\limsup_{n\to\infty}|a_n(t)|^{1/n}=\frac{L(t)}{|m_t|}\,\limsup_{n\to\infty}|T_n(b_t,c)|^{1/n}=\frac{L(t)M(t)}{|m_t|}=r(t).
\]
If $r(t)<1$ the series converges absolutely by the root test, and if $r(t)>1$ its terms are unbounded. Let $r(t)=1$, so that $|m_t|=L(t)M(t)$. The series converges by Lemma~\ref{l:expect}. For large $n$, $|a_n(t)|\ge\frac12|d|\,n\cdot c_tL^n n^{-1}\,|T_n(b_t,c)|\,|m_t|^{-n}=\frac12|d|c_t\,|T_n(b_t,c)|/M^n$, and the sum of the right-hand sides diverges by \eqref{eq:Tgrowth}.
\end{proof}

\begin{remark}[Truncation error]\label{r:trunc}
If $r(t)<1$, the remainders $E_N=\sum_{n\ge N}a_n(t)$ satisfy $\limsup_N|E_N|^{1/N}=r(t)$ as well: the upper bound follows from a geometric majorant with any ratio between $r(t)$ and $1$, and the lower bound from $a_N=E_N-E_{N+1}$. Thus $r(t)$ measures the number of correct digits gained per term, and Theorem~\ref{t:A}\,(ii) is a statement about this number.
\end{remark}

\subsection{Evaluation of the expectation}\label{ss:eval}
\begin{proof}[Proof of Theorem~\textup{\ref{t:A}\,(iii)}]
Let $t\in\RR$. The set $\RR$ is convex, it contains $0$ and it does not contain $z_\pm$; hence the function $(1-t/z_+)(1-t/z_-)=m_t/m$ has a unique continuous square root on $\RR$ with value $1$ at $0$.

Fix $w\in[-1,8]$ and put $\zeta=(w+t)/m_t$ and $\beta_\pm=b_t\pm2\sqrt c$, so that $V=\zeta(b_t+2\sqrt c\cos\varphi)$ and $|\zeta|M(t)\le1$. Let $\Psi(t,w)=\E_\varphi[(1-V)^{-1}]$, the expectation over $\varphi$ alone. For $|\zeta|M(t)<1$, Lemma~\ref{l:trinomial} gives
\begin{equation}\label{eq:Psi}
\Psi^2=\frac1{\mathcal N(\zeta)},\qquad \E_\varphi\Bigl[\frac V{(1-V)^2}\Bigr]=\zeta\,\frac{\partial}{\partial\zeta}\,\E_\varphi\Bigl[\frac1{1-\zeta(b_t+2\sqrt c\cos\varphi)}\Bigr]=-\frac12\,\zeta\,\mathcal N'(\zeta)\,\Psi^3,
\end{equation}
where $\mathcal N(\zeta)=(1-\beta_+\zeta)(1-\beta_-\zeta)=1-2b_t\zeta+\gamma m_t\zeta^2$. Both sides of each identity are continuous on the set of all $(t,w)\in\RR\times[-1,8]$, because $|1-V|$ is bounded below on compact subsets by Lemma~\ref{l:expect} and $\mathcal N(\zeta)\ne0$ by \eqref{eq:Nzeta} below; the pairs with $|\zeta|M(t)<1$ include all pairs with $r(t)<1$ and are therefore dense, the convex set $\RR$ being the closure of its interior. Hence \eqref{eq:Psi} holds on the whole set. By the identity \eqref{eq:key}, which is verified by expanding the left-hand side,
\begin{equation}\label{eq:Nzeta}
\begin{aligned}
\mathcal N\Bigl(\frac{w+t}{m_t}\Bigr)&=\frac{m_t-2b_t(w+t)+\gamma(w+t)^2}{m_t}=\frac{m\,Q(w)}{m_t},\\
\zeta\,\mathcal N'(\zeta)&=\frac{(w+t)\bigl(-2b+2\gamma w\bigr)}{m_t}=\frac{m\,(w+t)\,Q'(w)}{m_t}.
\end{aligned}
\end{equation}
Thus $\Psi(t,w)^2=(m_t/m)\,Q(w)^{-1}$. The function $\sqrt{m_t/m}\,Q(w)^{-1/2}$, with the positive root of $Q(w)>0$, is continuous and without zeros on the connected set $\RR\times[-1,8]$ and has the same square; at $(t,w)=(0,0)$ both functions are equal to $1$. Hence $\Psi(t,w)=\sqrt{m_t/m}\;Q(w)^{-1/2}$ everywhere, and \eqref{eq:Psi}, \eqref{eq:Nzeta} give
\begin{align*}
\E_\varphi\Bigl[\frac{e(t)}{1-V}+\frac{d\,V}{(1-V)^2}\Bigr]&=e(t)\Psi-\frac d2\,\frac{m\,(w+t)\,Q'(w)}{m_t}\,\Psi^3\\
&=\sqrt{\frac{m_t}{m}}\;\frac{e(t)\,Q(w)-\frac d2\,(w+t)\,Q'(w)}{Q(w)^{3/2}} .
\end{align*}
The integrand of \eqref{eq:SV} is bounded, so Fubini's theorem applies, and taking the expectation over $w$ gives \eqref{eq:affine}. The function $\Phi$ is affine in $t$ because $Q$ does not depend on $t$:
\begin{equation}\label{eq:Phi01}
\Phi(t)=\E\Bigl[\frac{e_0\,Q-\frac d2\,w\,Q'}{Q^{3/2}}\Bigr]+t\;\E\Bigl[\frac{e_1\,Q-\frac d2\,Q'}{Q^{3/2}}\Bigr].\qedhere
\end{equation}
\end{proof}

\begin{remark}\label{r:general}
Only two properties of $w$ were used in the proof of part~\textup{(iii)}: that it is a bounded real random variable and that the expectation \eqref{eq:SV} represents the series. The affine law therefore holds, with the same proof, for the binomial transforms of the moments of any bounded real random variable, on the set of real $t$ for which $\sup|V|<1$. The exact region and the exact rate in parts~\textup{(i)} and~\textup{(ii)} depend on Lemma~\ref{l:density}.
\end{remark}

\section{The families with \texorpdfstring{$c=1$}{c=1}, companion series and translation classes}\label{s:families}
In this section the rows $3$--$14$ of Theorem~\ref{t:B} are deduced from Theorem~\ref{t:A} and from published evaluations, the series of \cite{Sun20} are located in the families, and the coefficient of $t$ in the affine law is interpreted as a second series.

\subsection{The evaluations of Wang and Yang}\label{ss:WY}
The inner sum in the series of \cite{WY22} is the polynomial $\sum_j\binom n{2j}\binom{2j}jY^j=T_n(1,Y)$, and by Lemma~\ref{l:moments} the sequences of their Tables~2, 3 and~4 are $u_n(0)=f_n$, $u_n(1)=g_n$ and $u_n(-8)=\sum_k\binom nk(-8)^{n-k}f_k$. In the present notation the result used here reads as follows.

\begin{theorem}[Wang and Yang {\cite[Theorem~1]{WY22}}]\label{t:WY}
The entries $(A,B,X,Y,C)$ of Tables~\textup{2}, \textup{3} and~\textup{4} of \cite{WY22} satisfy
\begin{equation}\label{eq:WY}
\sum_{n=0}^{\infty}(An+B)\,u_n(t_0)\,X^n\,T_n(1,Y)=\frac C\pi,\qquad t_0=0,\ 1,\ -8\ \text{ for Tables }2,\ 3,\ 4\ \text{respectively}.
\end{equation}
\end{theorem}

Since $T_n(b,c)=b^nT_n(1,c/b^2)$, an entry with
\begin{equation}\label{eq:XY}
(X,Y)=\Bigl(\frac{b_{t_0}}{m_{t_0}},\ \frac{c}{b_{t_0}^2}\Bigr)
\end{equation}
is the series $S(t_0)$ of a core $(b,c,m)$ for any weight with $e(t_0)/d=B/A$, multiplied by $A/d$. One entry of Table~3 is printed with a second coordinate that cannot be correct (Proposition~\ref{p:misprints}); it is not used. Theorem~\ref{t:WY} is applied below only to entries with $Y>0$ at interior points of $\RR$; there the double series over $n$ and $j$ has terms of constant sign in $j$ and converges absolutely, by Theorem~\ref{t:A}\,(i).

\begin{table}[ht]
\centering
\caption{The two entries of \cite{WY22} that determine each of the rows $3$--$14$ of Table~\ref{tab:families}: the point $t_0$, the table and row, the translated parameters $(b_{t_0},m_{t_0})$ and the entry $(A,B,C)$.}\label{tab:inputs}
\smallskip
\footnotesize\setlength{\tabcolsep}{4.2pt}\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rrcrrrrl@{}}
\toprule
$i$&$t_0$&table, row&$b_{t_0}$&$m_{t_0}$&$A$&$B$&$C$\\
\midrule
$3$&$0$&$(2,3)$&$8$&$480$&$315$&$51$&$92\sqrt{5}$\\
&$1$&$(3,4)$&$\tfrac{65}{8}$&$\tfrac{3969}{8}$&$160$&$24$&$63\sqrt{3}$\\
$4$&$0$&$(2,4)$&$47$&$441$&$180$&$-8$&$483\sqrt{5}$\\
&$1$&$(3,3)$&$52$&$540$&$7$&$-1$&$30\sqrt{3}$\\
$5$&$0$&$(2,5)$&$194$&$-2352$&$495$&$138$&$112\sqrt{5}$\\
&$1$&$(3,5)$&$178$&$-1980$&$280$&$93$&$20\sqrt{33}$\\
$6$&$0$&$(2,6)$&$482$&$11616$&$630$&$75$&$374\sqrt{2}$\\
&$1$&$(3,6)$&$502$&$12600$&$176$&$15$&$25\sqrt{42}$\\
$7$&$0$&$(2,7)$&$898$&$11200$&$990$&$31$&$680\sqrt{7}$\\
&$1$&$(3,7)$&$970$&$13068$&$560$&$-23$&$693\sqrt{3}$\\
$8$&$0$&$(2,8)$&$1454$&$-13552$&$585$&$172$&$110\sqrt{7}$\\
&$-8$&$(4,11)$&$2702$&$-46800$&$385$&$-101$&$210\sqrt{13}$\\
$9$&$0$&$(2,9)$&$2114$&$101568$&$630$&$77$&$92\sqrt{15}$\\
&$1$&$(3,8)$&$2158$&$105840$&$12880$&$1353$&$4410\sqrt{3}$\\
$10$&$0$&$(2,11)$&$2302$&$-105984$&$94185$&$17014$&$8520\sqrt{23}$\\
&$-8$&$(4,14)$&$2702$&$-146016$&$1610$&$76$&$585\sqrt{3}$\\
$11$&$0$&$(2,12)$&$4354$&$-61952$&$5355$&$1381$&$968\sqrt{7}$\\
&$1$&$(3,11)$&$4048$&$-53550$&$24640$&$7552$&$2415\sqrt{17}$\\
$12$&$0$&$(2,13)$&$16898$&$475904$&$62370$&$6831$&$2912\sqrt{231}$\\
&$1$&$(3,12)$&$17498$&$510300$&$32032$&$2546$&$14175\sqrt{3}$\\
$13$&$0$&$(2,10)$&$9602$&$94080$&$2277$&$-412$&$2156\sqrt{15}$\\
&$1$&$(3,9)$&$10582$&$114264$&$6160$&$-1824$&$15939\sqrt{3}$\\
$14$&$0$&$(2,14)$&$39202$&$453600$&$12870$&$-439$&$6930\sqrt{14}$\\
&$1$&$(3,13)$&$42590$&$535392$&$560$&$-67$&$286\sqrt{22}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\textup{\ref{t:B}} for the rows $3$--$14$]
In these rows $c=1$ and $b>2$, so Lemma~\ref{l:slice}\,(a) applies with $A=|m|/(b+2)$; the twelve values of $A$ are greater than $8$ (the smallest is $A=9$, in row~$4$), so the cores are admissible, and the numbers $t_*$ of Table~\ref{tab:families} are those of the lemma. For each row, Table~\ref{tab:inputs} lists two entries of \cite{WY22} that satisfy \eqref{eq:XY} for $t_0=0$ and for a second point $t_1\in\{1,-8\}$; both points lie in the interior of $\RR\cap\R$. Let $e(t)$ be the affine function with $e(t_j)=dB_j/A_j$ for the two entries; it is the function $e(t)$ of Table~\ref{tab:families}. By Theorem~\ref{t:WY} and Lemma~\ref{l:slice}\,(c),
\[
\Phi(t_j)=\frac{S(t_j)}{\sqrt{m_{t_j}/m}}=\frac{\sqrt{|m|}}{\pi}\cdot\frac{d\,C_j}{A_j\sqrt{|m_{t_j}|}}\qquad(j=0,1).
\]
By Theorem~\ref{t:A}\,(iii) the function $\Phi$ is affine, hence $\Phi(t)=\sqrt{|m|}\,P(t)/\pi$ for the affine function $P$ with $P(t_j)=dC_j/(A_j\sqrt{|m_{t_j}|})$, and the same theorem gives \eqref{eq:B} on $\RR$. The two interpolations are carried out in exact arithmetic by the program of Section~\ref{s:code}; they give the functions $P(t)$ of Table~\ref{tab:families}. For instance, in row~$10$ one has $b_t=2302-50t$, $m_t=-(46-t)(b_t+2)$, and the entries at $t_0=0$ and $t_1=-8$ give
\begin{gather*}
e(0)=17014,\qquad e(-8)=\frac{94185\cdot76}{1610}=4446,\\
P(0)=\frac{8520\sqrt{23}}{\sqrt{105984}}=\frac{355\sqrt2}{4},\qquad P(-8)=\frac{94185\cdot585\sqrt3}{1610\sqrt{146016}}=\frac{1755\sqrt2}{16},
\end{gather*}
that is $e(t)=17014+1571t$ and $P(t)=(11360-335t)\sqrt2/128$. The statements about real $t$ follow from Theorem~\ref{t:A}\,(i) and Lemma~\ref{l:slice}.
\end{proof}

\subsection{The series of Sun with \texorpdfstring{$f_n$}{f\_n} and \texorpdfstring{$g_n$}{g\_n}}\label{ss:sun24}
The families were found by comparing the entries of \cite{Sun20}. The comparison is as follows.

\begin{proposition}\label{p:sun24}
For $i=1,\dots,12$ the series \textup{(6.$i$)} of \cite{Sun20} is the member $t=0$ of row~$i$ of Table~\textup{\ref{tab:families}}, and the series \textup{(7.1)}, \dots, \textup{(7.12)} are the members $t=1$ of the rows $1,2,4,3,5,6,7,9,10,11,13,12$, in this order. In each case Sun's series is obtained from \eqref{eq:B} by the homogeneity $T_n(kb,k^2c)=k^nT_n(b,c)$ with a positive rational $k$ and by dividing the weight and the constant by a common positive rational number.
\end{proposition}
\begin{proof}
For each of the twenty-four series the program determines $k$ from $b$, checks that $c$ and $m$ are $k^2$ and $k$ times the parameters $c$ and $m_t$ of the row, that the weights are proportional, and that the constants agree. For example, the member $t=1$ of row~$10$ has $(b_1,m_1)=(2252,-101430)$, weight $94185n+18585=315(299n+59)$ and value $\sqrt{101430}\cdot\frac{11025\sqrt2}{128}/\pi=315\cdot\frac{735\sqrt{115}}{64\pi}$; this is \eqref{eq:79}. The member $t=1$ of row~$1$ has $(b_1,m_1)=(\frac72,-\frac{81}2)$ and weight $24n+9$; with $k=2$ it becomes Sun's (7.1), $\sum_n(8n+3)g_nT_n(7,-8)/(-81)^n=9\sqrt3/(4\pi)$.
\end{proof}

\begin{remark}[The series (7.1)]\label{r:71}
In the first family $z_\pm=8\mp4\sqrt2\,\ii$, so that $|1-z_\pm|=9=L(1)$ and $r(1)=1$: Sun's series (7.1) is the boundary point $t_*=1$ of the family. By Theorem~\ref{t:A}\,(i) it converges, but not absolutely, and its terms are of exact order $n^{-1/2}$ up to oscillation. It is the only one of the fifty-four series of Section~\ref{s:54} that is not dominated by a geometric series.
\end{remark}

\subsection{The derivative identity and the companion series}\label{ss:companion}
Let $(b,c,m)$ be an admissible core with $b\ne0$ and put
\begin{equation}\label{eq:calF}
\begin{gathered}
\mathcal F(X,Y)=\sum_{n=0}^{\infty}f_n\,X^n\,T_n(1,Y),\\
X_0=\frac bm,\qquad Y_0=\frac c{b^2},\qquad k=X_0(1+4Y_0),\qquad \ell=2X_0(1-4Y_0).
\end{gathered}
\end{equation}
Since $X^nT_n(1,Y)=T_n(X,X^2Y)$, Lemmas~\ref{l:moments} and~\ref{l:trinomial} give, for $(X,Y)$ near $(X_0,Y_0)$,
\begin{equation}\label{eq:calFE}
\mathcal F(X,Y)=\E\bigl[\bigl(1-2Xw+X^2(1-4Y)\,w^2\bigr)^{-1/2}\bigr],
\end{equation}
the series being absolutely convergent there because $8\max|X_0\pm2X_0\sqrt{Y_0}|=8/\min|z_\pm|<1$. At $(X_0,Y_0)$ the radicand is $Q(w)$. Let $\theta_X=X\partial_X$ and $\theta_Y=Y\partial_Y$; the operator $\theta_Y$ multiplies the $j$-th term of $T_n(1,Y)=\sum_j\binom n{2j}\binom{2j}jY^j$ by $j$.

\begin{proposition}[Derivative identity]\label{p:deriv}
With the notation \eqref{eq:calF}, the affine function of Theorem~\textup{\ref{t:A}\,(iii)} is
\begin{equation}\label{eq:deriv}
\Phi(t)=(1+kt)\,\bigl(d\,\theta_X+e_0\bigr)\mathcal F+d\,\ell\,t\,\bigl(\theta_Y+\beta\bigr)\mathcal F,\qquad \beta=\frac{e_1+dX_0-k\,e_0}{d\,\ell},
\end{equation}
where all derivatives are evaluated at $(X_0,Y_0)$.
\end{proposition}
\begin{proof}
Write $\Lambda^2=\gamma/m=X_0^2(1-4Y_0)$, so that $Q=1-2X_0w+\Lambda^2w^2$, and let $J_0=\E[Q^{-3/2}]$, $I_1=\E[wQ^{-3/2}]$, $I_2=\E[w^2Q^{-3/2}]$. Differentiation of \eqref{eq:calFE} under the expectation gives, at $(X_0,Y_0)$,
\[
\mathcal F=J_0-2X_0I_1+\Lambda^2I_2,\qquad \theta_X\mathcal F=X_0I_1-\Lambda^2I_2,\qquad \theta_Y\mathcal F=2X_0^2Y_0\,I_2 .
\]
These relations express $I_2$, $I_1$ and $J_0$ through $\mathcal F$, $\theta_X\mathcal F$, $\theta_Y\mathcal F$, and a short computation with $Q'=-2X_0+2\Lambda^2w$ gives
\[
\E\bigl[Q'Q^{-3/2}\bigr]=-2X_0J_0+2\Lambda^2I_1=-2X_0\,\mathcal F-2k\,\theta_X\mathcal F-2\ell\,\theta_Y\mathcal F .
\]
By \eqref{eq:Phi01}, $\Phi(0)=\E[(e_0Q-\frac d2wQ')Q^{-3/2}]=(d\theta_X+e_0)\mathcal F$ and the coefficient of $t$ is $e_1\mathcal F-\frac d2\E[Q'Q^{-3/2}]=(e_1+dX_0)\mathcal F+dk\,\theta_X\mathcal F+d\ell\,\theta_Y\mathcal F$, which is $k(d\theta_X+e_0)\mathcal F+d\ell(\theta_Y+\beta)\mathcal F$.
\end{proof}

Thus the value $\Phi(0)$ is the series with weight linear in $n$, and the slope of $\Phi$ contains one new quantity, the series with weight linear in the inner index $j$. These are the two directions of \cite[Theorem~2]{WY22}.

\begin{corollary}[Companion series]\label{c:companions}
For each row of Table~\textup{\ref{tab:companions}},
\begin{equation}\label{eq:companion}
\sum_{n=0}^{\infty}f_n\,X^n\sum_{j=0}^{\lfloor n/2\rfloor}\binom n{2j}\binom{2j}j\,(A'j+B')\,Y^j=\frac{C'}{\pi},
\end{equation}
where the outer series converges absolutely.
\end{corollary}
\begin{proof}
Write $P(t)=P_0+P_1t$. Comparing \eqref{eq:deriv} with $\Phi(t)=\sqrt{|m|}P(t)/\pi$ at $t=0$ and in the coefficient of $t$ gives $(d\theta_X+e_0)\mathcal F=\sqrt{|m|}P_0/\pi$ and
\[
(\theta_Y+\beta)\,\mathcal F(X_0,Y_0)=\frac{\sqrt{|m|}\,(P_1-kP_0)}{d\,\ell\,\pi}.
\]
The table contains the smallest positive integer $A'$ for which $B'=A'\beta$ is an integer and $C'=A'\sqrt{|m|}(P_1-kP_0)/(d\ell)$ is an integer multiple of a square root of a squarefree integer.
\end{proof}

\begin{table}[ht]
\centering
\caption{Companion series \eqref{eq:companion} of the fourteen families, at $(X,Y)=(b/m,c/b^2)$.}\label{tab:companions}
\smallskip
\footnotesize\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrrl@{}}
\toprule
$i$&$X$&$Y$&$A'$&$B'$&$C'$\\
\midrule
$1$&$-\tfrac{1}{12}$&$-\tfrac{1}{8}$&$54$&$6$&$11\sqrt{2}$\\
$2$&$-\tfrac{1}{36}$&$-\tfrac{1}{32}$&$1782$&$127$&$267\sqrt{2}$\\
$3$&$\tfrac{1}{60}$&$1/8^2$&$9450$&$573$&$836\sqrt{5}$\\
$4$&$\tfrac{47}{441}$&$1/47^2$&$2835$&$172$&$402\sqrt{5}$\\
$5$&$-\tfrac{97}{1176}$&$1/194^2$&$1164240$&$43269$&$53627\sqrt{5}$\\
$6$&$\tfrac{241}{5808}$&$1/482^2$&$7318080$&$241113$&$592196\sqrt{2}$\\
$7$&$\tfrac{449}{5600}$&$1/898^2$&$11088000$&$365323$&$557240\sqrt{7}$\\
$8$&$-\tfrac{727}{6776}$&$1/1454^2$&$990990$&$28637$&$29194\sqrt{7}$\\
$9$&$\tfrac{1057}{50784}$&$1/2114^2$&$175966560$&$4625026$&$3926215\sqrt{15}$\\
$10$&$-\tfrac{1151}{52992}$&$1/2302^2$&$9982103040$&$256598149$&$161495088\sqrt{23}$\\
$11$&$-\tfrac{2177}{30976}$&$1/4354^2$&$331752960$&$8383433$&$8911408\sqrt{7}$\\
$12$&$\tfrac{8449}{237952}$&$1/16898^2$&$29682132480$&$659349207$&$148124704\sqrt{231}$\\
$13$&$\tfrac{4801}{47040}$&$1/9602^2$&$14995411200$&$394132667$&$477622376\sqrt{15}$\\
$14$&$\tfrac{19601}{226800}$&$1/39202^2$&$40864824000$&$907757869$&$1013790420\sqrt{14}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}\label{r:companion5}
Remark~9 of \cite{WY22} gives two examples of companion series for the Franel numbers. The first is row~$4$ of Table~\ref{tab:companions}. The second has the coefficients $(A',B',C')$ of row~$5$ and $X=-97/1176$, but it is printed with $Y=1/994^2$ instead of $1/194^2$; with the printed value the left-hand side of \eqref{eq:companion} differs from $C'/\pi$ by more than $1.44$ (Section~\ref{s:code}).
\end{remark}

\subsection{Translation classes}\label{ss:classes}
Whether two published evaluations belong to the same family can be decided from their arguments alone.

\begin{remark}[Translation classes]\label{r:classes}
For an entry with arguments $(X,Y)$ at the point $t_0$ put
\[
\alpha=\frac1{X(1-4Y)}-t_0,\qquad \delta=\frac{Y}{X^2(1-4Y)^2}.
\]
If \eqref{eq:XY} holds, then $X(1-4Y)=\gamma/b_{t_0}$, hence $\alpha=b/\gamma$ and $\delta=c/\gamma^2$, and $z_\pm=-\alpha\pm2\sqrt\delta$. Conversely $(\alpha,\delta)$ and $t_0$ determine $(X,Y)$. Thus two entries are members of one translation family of arguments if and only if their pairs $(\alpha,\delta)$ coincide; the pair is invariant under the rescaling $(b,c,m)\mapsto(kb,k^2c,km)$. Table~\ref{tab:classes} lists the pairs of the fourteen families and the rows of Tables~2--4 of \cite{WY22} in each class. The forty-five entries of these three tables form nine classes with three members, five with two and eight with one, after the correction of the entry marked with an asterisk (Proposition~\ref{p:misprints}); as printed they form eight, six and nine classes. The eight entries that belong to no class with a second member are the rows $2,3,6,7,9,12,15,17$ of Table~4. This classification concerns translations only; it says nothing about other relations between the entries.
\end{remark}

\begin{table}[ht]
\centering
\caption{The invariants $(\alpha,\delta)=(b/\gamma,c/\gamma^2)$ of the fourteen families and the rows of Tables~2, 3 and~4 of \cite{WY22} that are their members at $t=0$, $1$ and $-8$. Bold numbers are the entries of Table~\ref{tab:inputs}.}\label{tab:classes}
\smallskip
\footnotesize\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrccc@{}}
\toprule
$i$&$\alpha$&$\delta$&Table 2&Table 3&Table 4\\
\midrule
$1$&$-8$&$-8$&$1$&$1$&$1$\\
$2$&$-32$&$-32$&$2$&$2$&$4$\\
$3$&$64$&$64$&$\mathbf{3}$&$\mathbf{4}$&$5$\\
$4$&$\tfrac{47}{5}$&$\tfrac{1}{25}$&$\mathbf{4}$&$\mathbf{3}$&--\\
$5$&$-\tfrac{97}{8}$&$\tfrac{1}{256}$&$\mathbf{5}$&$\mathbf{5}$&$8$\\
$6$&$\tfrac{241}{10}$&$\tfrac{1}{400}$&$\mathbf{6}$&$\mathbf{6}$&$10$\\
$7$&$\tfrac{449}{36}$&$\tfrac{1}{5184}$&$\mathbf{7}$&$\mathbf{7}$&--\\
$8$&$-\tfrac{727}{78}$&$\tfrac{1}{24336}$&$\mathbf{8}$&--&$\mathbf{11}$\\
$9$&$\tfrac{1057}{22}$&$\tfrac{1}{1936}$&$\mathbf{9}$&$\mathbf{8}$&$13$\\
$10$&$-\tfrac{1151}{25}$&$\tfrac{1}{2500}$&$\mathbf{11}$&$10^{*}$&$\mathbf{14}$\\
$11$&$-\tfrac{2177}{153}$&$\tfrac{1}{93636}$&$\mathbf{12}$&$\mathbf{11}$&$16$\\
$12$&$\tfrac{8449}{300}$&$\tfrac{1}{360000}$&$\mathbf{13}$&$\mathbf{12}$&$18$\\
$13$&$\tfrac{4801}{490}$&$\tfrac{1}{960400}$&$\mathbf{10}$&$\mathbf{9}$&--\\
$14$&$\tfrac{19601}{1694}$&$\tfrac{1}{11478544}$&$\mathbf{14}$&$\mathbf{13}$&--\\
\bottomrule
\end{tabular}
\end{table}

\section{The two families with \texorpdfstring{$c=-2$}{c=-2}}\label{s:cubic}
The rows $1$ and $2$ of Table~\ref{tab:families} are proved in this section without any tabulated special value. For these rows the order of summation matters: if absolute values are taken inside the sum \eqref{eq:T} defining $T_n(4,-2)$, the series (6.1) of \cite{Sun20} has the exponential rate $8(4+2\sqrt2)/48>1$, whereas $r(0)=8/\sqrt{96}<1$. The proof evaluates the expectation \eqref{eq:affine} in closed form. Throughout this section
\[
p(u)=(1+u)(1-8u),\qquad j(u)=\frac{27u}{(1+4u)^3},\qquad G=\Fh{1/3} .
\]

\subsection{Three classical ingredients}\label{ss:ingredients}
The first is Franel's recurrence, in the form of a differential equation and of a hypergeometric generating function.

\begin{lemma}[Franel numbers]\label{l:franel}
For $n\ge2$ one has $n^2f_n=(7n(n-1)+2)f_{n-1}+8(n-1)^2f_{n-2}$. The function $\mathsf F(u)=\sum_nf_nu^n$ satisfies $\frac{\dd}{\dd u}\bigl(u\,p(u)\,\mathsf F'\bigr)=(2+8u)\,\mathsf F$, and for real $u$ with $|u|<1/8$
\begin{equation}\label{eq:franelgf}
\sum_{n=0}^{\infty}f_nu^n=\frac{G(j(u))}{1+4u}.
\end{equation}
\end{lemma}
\begin{proof}
The recurrence is due to Franel \cite{Fra94}. It is also the sum over $k$ of the identity
\[
n^2a_{n,k}-(7n(n-1)+2)a_{n-1,k}-8(n-1)^2a_{n-2,k}=a_{n,k+1}E_{n,k+1}-a_{n,k}E_{n,k},\qquad a_{n,k}=\binom nk^3,
\]
with $E_{n,k}=\frac{k^3}{n^3(n-1)}\bigl(4k^3+(6-18n)k^2+(27n^2-15n)k-14n^3+10n^2\bigr)$, which after division by $a_{n,k}$ is an identity between rational functions of $n$ and $k$; the right-hand side telescopes to zero. Comparing coefficients, the recurrence is equivalent to the differential equation, whose solutions that are holomorphic at $0$ are the multiples of $\mathsf F$ because $f_1=2f_0$. A substitution into the Gauss equation \eqref{eq:gauss} with $s=1/3$ shows that $G(j(u))/(1+4u)$ satisfies the same equation; it is holomorphic at $0$ with value $1$. On the interval $(-\frac18,\frac18)$ both sides of \eqref{eq:franelgf} are real-analytic, since $j(u)<1$ there.
\end{proof}

The second ingredient is the product formula of Wan and Zudilin for the Franel numbers \cite[Theorem~1]{WZ12}; a proof is included because the same computation is needed again in Section~\ref{s:fold}. For complex $u,v$ let
\begin{equation}\label{eq:rho}
\begin{gathered}
E=1+8uv,\qquad \rho_1=\frac{u\,p(v)}{E^2},\qquad \rho_2=\frac{v\,p(u)}{E^2},\\
X=\rho_1+\rho_2,\qquad \Lambda=\rho_1-\rho_2=\frac{u-v}{E},\qquad \eta=\frac{E}{(1+4u)(1+4v)} .
\end{gathered}
\end{equation}

\begin{lemma}[Product formula]\label{l:product}
For $(u,v)$ in a neighbourhood of the origin of $\C^2$,
\begin{equation}\label{eq:product}
\E\bigl[(1-2Xw+\Lambda^2w^2)^{-1/2}\bigr]=\sum_{n=0}^\infty f_n\sum_{i=0}^n\binom ni^2\rho_1^{\,i}\rho_2^{\,n-i}=E\,\mathsf F(u)\,\mathsf F(v)=\eta\;G(j(u))\,G(j(v)).
\end{equation}
The equality of the first and the last member holds, with the positive square root, for all real $(u,v)$ with $0\le u<\frac18$ and $-\frac18<v\le0$, and both members are real-analytic in a neighbourhood of every such point.
\end{lemma}
\begin{proof}
The inner sum is the constant term of $((1+z)(\rho_1+\rho_2/z))^n$, that is $T_n(\rho_1+\rho_2,\rho_1\rho_2)$, and by Lemma~\ref{l:trinomial} its generating function is $(1-2X\zeta+\Lambda^2\zeta^2)^{-1/2}$; with $\E[w^n]=f_n$ this gives the first equality for small $u,v$. The last equality is \eqref{eq:franelgf}.

For the middle one let $\mathcal L_u=\frac{\dd}{\dd u}u\,p(u)\frac{\dd}{\dd u}-8u$, so that $\mathcal L_u\mathsf F=2\mathsf F$ by Lemma~\ref{l:franel}. The map $(u,v)\mapsto(\rho_1,\rho_2)$ has the identity as linear part at the origin; hence every holomorphic function near the origin is of the form $h(\rho_1,\rho_2)$. For every such $h$,
\begin{equation}\label{eq:operator}
E\,(\mathcal L_u-\mathcal L_v)\,\frac{h(\rho_1,\rho_2)}{E}=\frac{p(u)p(v)-81uv}{E^2}\,\Bigl(\rho_1h_{11}+h_1-\rho_2h_{22}-h_2\Bigr),
\end{equation}
where indices denote partial derivatives of $h$. Both sides are second-order differential operators in $h$, so it suffices to verify \eqref{eq:operator} for the six monomials of degree at most two; this is a computation with rational functions. Apply \eqref{eq:operator} to the function $h$ with $h(\rho_1,\rho_2)=E\,\mathsf F(u)\mathsf F(v)$: the left-hand side is $E(2-2)\mathsf F(u)\mathsf F(v)=0$, and the first factor on the right is $1$ at the origin. Hence the coefficients $h_{i,j}$ of $h=\sum h_{i,j}\rho_1^i\rho_2^j$ satisfy $(i+1)^2h_{i+1,j}=(j+1)^2h_{i,j+1}$. For $v=0$ one has $\rho_2=0$, $\rho_1=u$ and $E=1$, so $h_{i,0}=f_i$. The unique solution is $h_{i,j}=\binom{i+j}{i}^2f_{i+j}$.

Let $0\le u<\frac18$ and $-\frac18<v\le0$. Then $p(u),p(v)>0$, $E>0$, $j(u)\in[0,1)$ and $j(v)\le0$, so the last member of \eqref{eq:product} is real-analytic near $(u,v)$. Moreover $1-2Xw+\Lambda^2w^2=(1-Xw)^2-4\rho_1\rho_2w^2$ and $\rho_1\rho_2=uv\,p(u)p(v)/E^4\le0$, so the radicand is positive for $-1\le w\le8$ (if $uv=0$ it is $(1-Xw)^2$ with $|X|<\frac18$), and the first member is real-analytic near $(u,v)$ as well. The two members agree near the origin and along the segment from the origin to $(u,v)$, which stays in the same set; hence they agree at $(u,v)$.
\end{proof}

The third ingredient is a cubic transformation and the Wronskian of the Gauss equation.

\begin{lemma}[Cubic transformation]\label{l:cubictr}
For $-1<k<1$ let $\xi(k)=\frac14k^2(k+3)$ and $\zeta(k)=\frac{k(k+3)^2}{2(1+k)^3}$. Then $\xi(k)<1$, $\zeta(k)<1$ and
\begin{equation}\label{eq:cubictr}
G(\zeta(k))=(1+k)\,G(\xi(k)).
\end{equation}
\end{lemma}
\begin{proof}
One has $0\le\xi<1$ on $(-1,1)$ and $1-\zeta(k)=(k-1)^2(k+2)/(2(1+k)^3)>0$. If $J(k)$ is a function with $J'\ne0$, then $G(J(k))$ satisfies $y''+\mathcal Ay'+\mathcal By=0$ with
\[
\mathcal A=\frac{(1-2J)J'}{J(1-J)}-\frac{J''}{J'},\qquad \mathcal B=-\frac{2J'^2}{9J(1-J)},
\]
and multiplying the solutions by a function with logarithmic derivative $\lambda$ changes $(\mathcal A,\mathcal B)$ to $(\mathcal A-2\lambda,\ \mathcal B-\mathcal A\lambda+\lambda^2-\lambda')$. For $(J,\lambda)=(\xi,0)$ and $(J,\lambda)=(\zeta,-1/(1+k))$ the two pairs of rational functions coincide. For $J=\xi$ one finds $\mathcal A=1/k+O(1)$ and $\mathcal B=O(1)$ at $k=0$, so the equation has a double exponent $0$ there and only one solution that is holomorphic at $0$ with value $1$. Both sides of \eqref{eq:cubictr} are such solutions, and both are real-analytic on $(-1,1)$.
\end{proof}

\begin{lemma}[Wronskian]\label{l:wronskian}
For $0<s<1$ and $0<u<1$,
\begin{equation}\label{eq:wr}
\Fh s(u)\,\Fh s'(1-u)+\Fh s'(u)\,\Fh s(1-u)=\frac{\sin\pi s}{\pi\,u(1-u)} .
\end{equation}
\end{lemma}
\begin{proof}
The Gauss equation \eqref{eq:gauss} is invariant under $u\mapsto1-u$, so $\Fh s(u)$ and $\Fh s(1-u)$ are two solutions; the negative of the left-hand side of \eqref{eq:wr} is their Wronskian, and by Abel's formula its product with $u(1-u)$ is constant. As $u\to0^+$, $\Fh s(u)\to1$ and $\Fh s'(u)\to s(1-s)$, while $\Fh s(1-u)=-\frac{\sin\pi s}{\pi}\log u+O(1)$ and $\Fh s'(1-u)=\frac{\sin\pi s}{\pi u}+O(\log u)$ by the expansion of ${}_2F_1(a,b;a+b;\cdot)$ at $1$ \cite[(15.8.10)]{DLMF} and $\Gamma(s)\Gamma(1-s)=\pi/\sin\pi s$. Hence the constant is $\sin(\pi s)/\pi$.
\end{proof}

\subsection{The directional derivative}\label{ss:direction}
Let $(b,c,m)$ be an admissible core and write $X=b/m$ and $\Lambda^2=\gamma/m$, so that $Q(w)=1-2Xw+\Lambda^2w^2$. For $(X',\Lambda')$ near $(X,\Lambda)$ let $\mathcal K(X',\Lambda')=\E[(1-2X'w+\Lambda'^2w^2)^{-1/2}]$.

\begin{lemma}\label{l:direction}
The affine function of Theorem~\textup{\ref{t:A}\,(iii)} is
\begin{equation}\label{eq:direction}
\Phi(t)=\bigl(e(t)+d\,Xt\bigr)\,\mathcal K+d\,\bigl(\dot X\,\partial_X+\dot\Lambda\,\partial_\Lambda\bigr)\mathcal K,\qquad \dot X=X+t\,(2X^2-\Lambda^2),\quad \dot\Lambda=\Lambda\,(1+Xt),
\end{equation}
with all terms evaluated at $(X,\Lambda)$.
\end{lemma}
\begin{proof}
Since $-\frac12Q'Q^{-3/2}=\frac{\dd}{\dd w}Q^{-1/2}$, formula \eqref{eq:affine} reads $\Phi(t)=\E[e(t)\,Q(w)^{-1/2}+d\,(w+t)\frac{\dd}{\dd w}Q(w)^{-1/2}]$, and the second term is the derivative at $h=0$ of $\E[Q((1+h)w+ht)^{-1/2}]$. Expanding,
\begin{gather*}
Q\bigl((1+h)w+ht\bigr)=c_0\,\bigl(1-2X_hw+\Lambda_h^2w^2\bigr),\\
c_0=1-2Xht+\Lambda^2h^2t^2,\qquad X_h=\frac{(1+h)(X-\Lambda^2ht)}{c_0},\qquad \Lambda_h=\frac{\Lambda(1+h)}{\sqrt{c_0}},
\end{gather*}
so that $\E[Q((1+h)w+ht)^{-1/2}]=c_0^{-1/2}\,\mathcal K(X_h,\Lambda_h)$. At $h=0$ the derivatives of $c_0^{-1/2}$, $X_h$ and $\Lambda_h$ are $Xt$, $\dot X$ and $\dot\Lambda$.
\end{proof}

\subsection{Evaluation at two points}\label{ss:points}
For $i=1,2$ let $(u_i,v_i)$ be the points
\begin{align*}
u_1&=\tfrac18\,(1+3\sqrt2-3\sqrt3),& v_1&=\tfrac14\,(-22-15\sqrt2+12\sqrt3+9\sqrt6),\\
u_2&=\tfrac1{16}\,(14+12\sqrt3-9\sqrt6-9\sqrt2),& v_2&=\tfrac12\,(-89-51\sqrt3+36\sqrt6+63\sqrt2),
\end{align*}
which satisfy $0<u_i<\frac18$ and $-\frac18<v_i<0$ (numerically $u_1\approx0.00581$, $v_1\approx-0.0958$, $u_2\approx0.000706$, $v_2\approx-0.0288$). At $(u_i,v_i)$ the functions \eqref{eq:rho} take the values $X=b/m$ and $\Lambda=\sqrt{b^2+8}/|m|$ of row~$i$, namely $(X,\Lambda)=(-\frac1{12},\frac{\sqrt6}{24})$ and $(-\frac1{36},\frac{\sqrt2}{48})$. Put $x=j(u_i)$ and $y=j(v_i)$. Table~\ref{tab:cubic} gives $x$ and two numbers $k_-,k_+\in(-1,1)$ with
\begin{equation}\label{eq:branches}
\xi(k_-)=\xi(k_+)=x,\qquad \zeta(k_-)=y,\qquad \zeta(k_+)=z,
\end{equation}
where $z=1-x$ in row~$1$ and $z=\frac12$ in row~$2$.

\begin{table}[ht]
\centering
\caption{Data for the two families with $c=-2$: the point $x=j(u_i)$, the two parameters of \eqref{eq:branches}, the pair $(s,\nu)$ of \eqref{eq:snu} and the coefficients of \eqref{eq:UW}.}\label{tab:cubic}
\smallskip
\footnotesize\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}cccccccc@{}}
\toprule
$i$&$x$&$k_-$&$k_+$&$z$&$(s,\nu)$&$\cU_i(t)$&$\cW_i(t)$\\
\midrule
$1$&$\frac{2-\sqrt2}4$&$\frac{\sqrt6-\sqrt2}2-1$&$\sqrt2-1$&$1-x$&$\bigl(1,\frac{2\sqrt2}3\bigr)$&$\frac{(32-5t)\sqrt6}{27}$&$\frac{(32-5t)\sqrt3}{9}$\\[3pt]
$2$&$\frac12-\frac{5\sqrt3}{18}$&$\sqrt2-1-\frac{\sqrt3}3$&$\frac{2\sqrt3}3-1$&$\frac12$&$\bigl(9,2\sqrt3\bigr)$&$\frac{4(104-5t)\sqrt2}{9}$&$\frac{2(104-5t)\sqrt6}{27}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\textup{\ref{t:B}} for the rows $1$ and $2$]
In these rows $c=-2$, $m<0$ and $z_\pm=8\mp4\sqrt2\,\ii$ and $32\mp8\sqrt2\,\ii$ respectively, so $|z_\pm|^2=96$ and $1152$ and the cores are admissible; Lemma~\ref{l:slice}\,(b) gives $t_*=(96-64)/32=1$ and $t_*=(1152-64)/80=\frac{68}5$. By Theorem~\ref{t:A}\,(iii) it suffices to show that $\Phi(t)=\sqrt{|m|}\,P(t)/\pi$.

\emph{Step 1: coordinates $(u,v)$.} By Lemma~\ref{l:product}, $\mathcal K(X,\Lambda)=\eta\,G(j(u))G(j(v))$ near $(u_i,v_i)$. The Jacobian determinant of $(u,v)\mapsto(X,\Lambda)$ is $-2(p(u)p(v)-81uv)/E^4$, which is not zero at $(u_i,v_i)$ because $p(u_i)p(v_i)>0>81u_iv_i$. Let $(\dot u,\dot v)$ be the image of $(\dot X,\dot\Lambda)$ under the inverse Jacobian matrix. Then \eqref{eq:direction} becomes
\begin{equation}\label{eq:ABC}
\Phi(t)=\mathsf A\,G(x)G(y)+\mathsf B\,G'(x)G(y)+\mathsf C\,G(x)G'(y),
\end{equation}
with $\mathsf A=(e(t)+dXt)\,\eta+d\,(\eta_u\dot u+\eta_v\dot v)$, $\mathsf B=d\,\eta\,j'(u)\,\dot u$ and $\mathsf C=d\,\eta\,j'(v)\,\dot v$, evaluated at $(u_i,v_i)$. These three numbers are affine functions of $t$ with coefficients in $\Q(\sqrt2,\sqrt3)$.

\emph{Step 2: the branch $k_-$.} For $k\in(-1,1)$ with $\xi'(k)\ne0$ put
\begin{equation}\label{eq:snu}
\varsigma(k)=\frac{\zeta'(k)}{\xi'(k)},\qquad \varkappa(k)=\frac1{(1+k)\,\xi'(k)} .
\end{equation}
Lemma~\ref{l:cubictr} and its derivative with respect to $k$ give
\begin{equation}\label{eq:Gy}
G(\zeta(k))=(1+k)\,G(\xi(k)),\qquad G'(\zeta(k))=\frac{1+k}{\varsigma(k)}\,\Bigl(\varkappa(k)\,G(\xi(k))+G'(\xi(k))\Bigr).
\end{equation}
With $k=k_-$, $(r,\mu)=(\varsigma(k_-),\varkappa(k_-))$ and \eqref{eq:branches}, formula \eqref{eq:ABC} becomes
\begin{equation}\label{eq:UW}
\Phi(t)=\cU_i(t)\,G(x)^2+\cW_i(t)\,G(x)G'(x),\qquad \cU_i=(1+k_-)\Bigl(\mathsf A+\frac{\mathsf C\mu}{r}\Bigr),\quad \cW_i=(1+k_-)\Bigl(\mathsf B+\frac{\mathsf C}{r}\Bigr).
\end{equation}
The values of $\cU_i$ and $\cW_i$ are given in Table~\ref{tab:cubic}; they are obtained by exact arithmetic in $\Q(\sqrt2,\sqrt3)$ from the definitions (Section~\ref{s:code}).

\emph{Step 3: the branch $k_+$ and the Wronskian.} Let $(s,\nu)=(\varsigma(k_+),\varkappa(k_+))$, as in Table~\ref{tab:cubic}. By \eqref{eq:Gy} with $k=k_+$,
\begin{equation}\label{eq:Gz}
G(z)=(1+k_+)\,G(x),\qquad G'(z)=\frac{1+k_+}{s}\,\bigl(\nu\,G(x)+G'(x)\bigr).
\end{equation}
In row~$1$, $z=1-x$ and $s=1$, and \eqref{eq:Gz} gives
\[
G(x)G'(1-x)+G'(x)G(1-x)=(1+k_+)\Bigl(\frac\nu s\,G(x)^2+\Bigl(1+\frac1s\Bigr)G(x)G'(x)\Bigr).
\]
The table shows that $(\cU_1,\cW_1)=P(t)\,(1+k_+)\,(\nu/s,\ 1+1/s)$ with $P(t)=(32-5t)\sqrt6/36$. By Lemma~\ref{l:wronskian} with $s=\frac13$ and $x(1-x)=\frac18$,
\[
\Phi(t)=P(t)\,\frac{\sqrt3/2}{\pi\,x(1-x)}=\frac{4\sqrt3\,P(t)}{\pi}=\frac{\sqrt{48}\,P(t)}{\pi}.
\]
In row~$2$, $z=\frac12$, and \eqref{eq:Gz} gives $\nu\,G(x)^2+G(x)G'(x)=s\,G(\frac12)G'(\frac12)/(1+k_+)^2$. The table shows that $\cU_2=\nu\,\cW_2$, and Lemma~\ref{l:wronskian} at $u=\frac12$ gives $G(\frac12)G'(\frac12)=\sqrt3/\pi$. Hence, with $s=9$, $(1+k_+)^2=\frac43$ and $P(t)=(104-5t)/8$,
\[
\Phi(t)=\cW_2(t)\,\frac{s\sqrt3}{(1+k_+)^2\,\pi}=\frac{2(104-5t)\sqrt6}{27}\cdot\frac{27\sqrt3}{4\pi}=\frac{12\sqrt2\,P(t)}{\pi}=\frac{\sqrt{288}\,P(t)}{\pi}.
\]
The statements about real $t$ follow from Theorem~\ref{t:A}\,(i) and Lemma~\ref{l:slice}.
\end{proof}

\begin{remark}\label{r:cubic}
In row~$1$ the point $z$ is the complement of $x$, but the slope $s$ of the correspondence at this point is $+1$; the relation $z=1-x$ holds at the point only. The members $t=0$ and $t=1$ of the two rows are the series (6.1), (6.2), (7.1) and (7.2) of \cite{Sun20}, and the member $t=-8$ of row~$1$ is the first entry of Table~4 of \cite{WY22}; the proof above is independent of these entries.
\end{remark}

\section{The centred sequence}\label{s:centred}
By Theorem~\ref{t:A}\,(ii) the member $t=-7/2$ of every family has the smallest exponential rate. The interval $[-1,8]$ is then centred, $2w-7\in[-9,9]$, and the moments $H_n$ of \eqref{eq:Hn} are integers.

\begin{lemma}[The sequence $H_n$]\label{l:H}
The integers $H_n=\E[(2w-7)^n]$ satisfy $|H_n|\le9^n$ and, for $n\ge0$ and with $H_{-1}=H_{-2}=0$,
\begin{equation}\label{eq:Hrec}
(n+1)^2H_{n+1}=-(7n(n+1)+3)\,H_n+81\,n^2H_{n-1}+567\,n(n-1)\,H_{n-2}.
\end{equation}
Moreover
\begin{equation}\label{eq:Hasymp}
H_n=\frac{9^{n+1}}{8\pi\sqrt3\,(n+1)}\,\bigl(1+4\,(-1)^n\bigr)+O\Bigl(\frac{9^n}{n^2}\Bigr)\qquad(n\to\infty).
\end{equation}
\end{lemma}
\begin{proof}
The bound is clear. The generating function is $\sum_nH_nz^n=\E[(1-z(2w-7))^{-1}]=(1+7z)^{-1}\,\mathsf F(2z/(1+7z))$ with $\mathsf F$ as in Lemma~\ref{l:franel}. Substituting this expression into the differential equation of that lemma shows that it is annihilated by the operator $\vartheta^2+z(7\vartheta^2+7\vartheta+3)-81z^2(\vartheta+1)^2-567z^3(\vartheta+1)(\vartheta+2)$, $\vartheta=z\,\dd/\dd z$; the coefficient of $z^{n+1}$ is \eqref{eq:Hrec}. The asymptotic formula is \eqref{eq:asymp} at $t=-7/2$, multiplied by $2^n$.
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{c:centred}}]
The point $\tc=-7/2$ is real and lies in the interior of $\RR$, so Theorem~\ref{t:B} gives $S(\tc)=\sqrt{|m_{\tc}|}\,P(\tc)/\pi$ with absolute convergence. Write $b_{\tc}=p/q$ in lowest terms with $q>0$. By homogeneity $T_n(p/q,c)=q^{-n}T_n(p,q^2c)$, and $u_n(\tc)=2^{-n}H_n$, hence
\[
u_n(\tc)\,\frac{T_n(b_{\tc},c)}{m_{\tc}^{\,n}}=H_n\,\frac{T_n(\mathsf b,\mathsf c)}{\mathsf m^n},\qquad (\mathsf b,\mathsf c,\mathsf m)=(p,\ q^2c,\ 2q\,m_{\tc}).
\]
Dividing the weight $(d,e(\tc))$ and the value by the positive rational number that makes the weight a pair of coprime integers $(\mathsf d,\mathsf e)$ gives \eqref{eq:centred} with the entries of Table~\ref{tab:centred}; the arithmetic is done by the program of Section~\ref{s:code}. The rate is $\varrho=r(\tc)$ by Theorem~\ref{t:A}\,(i), and $r(\tc)=\frac92/\min|z_\pm+\frac72|$ by \eqref{eq:rmin}.
\end{proof}

\begin{table}[ht]
\centering
\caption{The fourteen centred series \eqref{eq:centred}. The last column is the exact exponential rate $\varrho=r(-7/2)$ of the terms.}\label{tab:centred}
\smallskip
\footnotesize\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrrrlr@{}}
\toprule
$i$&$\mathsf d$&$\mathsf e$&$\mathsf b$&$\mathsf c$&$\mathsf m$&$\mathsf C$&$\varrho$\\
\midrule
$1$&$16$&$3$&$23$&$-32$&$-657$&$11\sqrt{219}/8$&$\sqrt{9/73}$\\
$2$&$88$&$15$&$71$&$-128$&$-5553$&$81\sqrt{617}/32$&$\sqrt{9/617}$\\
$3$&$280$&$57$&$121$&$256$&$13617$&$37\sqrt{4539}/16$&$\tfrac{9}{89}$\\
$4$&$10$&$3$&$59$&$4$&$693$&$9\sqrt{385}/8$&$\tfrac{9}{11}$\\
$5$&$880$&$81$&$250$&$1$&$-7812$&$10\sqrt{6510}$&$\tfrac{9}{31}$\\
$6$&$2464$&$585$&$412$&$1$&$16974$&$271\sqrt{2829}/10$&$\tfrac{9}{41}$\\
$7$&$1760$&$501$&$646$&$1$&$11592$&$123\sqrt{161}$&$\tfrac{81}{161}$\\
$8$&$11440$&$579$&$2000$&$1$&$-51282$&$219\sqrt{2849}$&$\tfrac{13}{37}$\\
$9$&$3680$&$671$&$1960$&$1$&$174618$&$111\sqrt{48505}/14$&$\tfrac{9}{89}$\\
$10$&$20930$&$2559$&$2477$&$1$&$-245421$&$8355\sqrt{27269}/128$&$\tfrac{1}{11}$\\
$11$&$13090$&$1149$&$5425$&$1$&$-192357$&$3405\sqrt{149611}/128$&$\tfrac{81}{319}$\\
$12$&$160160$&$34381$&$14798$&$1$&$729936$&$1099\sqrt{212898}/6$&$\tfrac{25}{137}$\\
$13$&$1265$&$281$&$6172$&$1$&$77742$&$2541\sqrt{8638}/128$&$\tfrac{441}{617}$\\
$14$&$22880$&$6069$&$27344$&$1$&$441378$&$275\sqrt{24521}/2$&$\tfrac{121}{217}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Explicit tails]\label{r:tails}
Since $|H_n|\le9^n$ and $|T_n(\mathsf b,\mathsf c)|\le(\max|\mathsf b\pm2\sqrt{\mathsf c}|)^n$ by \eqref{eq:Tavg}, the $n$-th term of \eqref{eq:centred} is at most $(|\mathsf d|n+|\mathsf e|)\varrho^n$ in modulus, with the same $\varrho$, and the sum of the terms with $n\ge N$ is at most $\varrho^N\bigl((|\mathsf d|N+|\mathsf e|)/(1-\varrho)+|\mathsf d|\varrho/(1-\varrho)^2\bigr)$. The smallest rate is $\varrho=1/11$, in row~$10$; this series gains slightly more than one decimal digit per term, and each term is computed from the two preceding terms of $T_n$ and the three preceding terms of $H_n$ by \eqref{eq:Hrec}.
\end{remark}

\section{The Zagier numbers and a product of two Gauss functions}\label{s:fold}
The remaining sections are devoted to Theorem~\ref{t:C}. From here on $x$ and $y$ denote real numbers, and $F=\Fh{1/4}$. The Zagier numbers \eqref{eq:seq} are the moments of a random variable as well: $Z_n$ is the constant term of $(4+X+X^{-1}+Y+Y^{-1})^n$, so $0\le Z_n\le8^n$. For $X=ST$ and $Y=S/T$ one has $X+X^{-1}+Y+Y^{-1}=(S+S^{-1})(T+T^{-1})$, so the odd moments of this sum vanish and its moment of order $2i$ is $\binom{2i}i^2$; hence
\begin{equation}\label{eq:Zgf}
\mathsf G(u):=\sum_{n=0}^{\infty}Z_nu^n=\frac1{1-4u}\,\Fh{1/2}\Bigl(\frac{16u^2}{(1-4u)^2}\Bigr)\qquad(|u|<\tfrac18).
\end{equation}

\begin{lemma}[Product formula for the Zagier numbers]\label{l:fold}
Let $b>2$ and let $z$ be real with $8(b+2)|z|<1$. Put
\begin{equation}\label{eq:fold}
\begin{aligned}
a&=4z\sqrt{b^2-4},&\delta&=\sqrt{1-16bz+4a^2},&\omega&=\tfrac12(1-\delta),&\omega'&=1-\omega,\\
\sH&=\omega^2+\omega'^2,&\sT&=\sqrt{\sH-a^2},&x&=\frac{(\omega\sT-\omega'a)^2}{\sH^2},&y&=\frac{(\omega\sT+\omega'a)^2}{\sH^2}.
\end{aligned}
\end{equation}
Then both radicands are positive, $0\le x<1$, $0\le y<1$, and
\begin{equation}\label{eq:foldid}
\sum_{n=0}^{\infty}Z_n\,T_n(b,1)\,z^n=\sH^{-1/2}\,F(x)\,F(y).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Radicands and ranges.} One has $1-16bz+4a^2=(1-8(b+2)z)(1-8(b-2)z)>0$, hence $0<\delta$, $\omega<\frac12<\omega'$ and $\omega\omega'=\frac14(1-\delta^2)=4bz-a^2$, so that $\sH=1-2\omega\omega'=1-8bz+2a^2$ and $\sH-a^2=(1-4(b+2)z)(1-4(b-2)z)>0$. Since $\sT^2+a^2=\sH$,
\[
(\omega\sT\mp\omega'a)^2+(\omega'\sT\pm\omega a)^2=(\omega^2+\omega'^2)(\sT^2+a^2)=\sH^2,
\]
so $1-x=(\omega'\sT+\omega a)^2/\sH^2$ and $1-y=(\omega'\sT-\omega a)^2/\sH^2$. If one of these vanished, then $\omega'^2\sT^2=\omega^2a^2$, that is $\omega'^2\sH=a^2\sH$, which is impossible because $|a|<4(b+2)|z|<\frac12<\omega'$. Both sides of \eqref{eq:foldid} are therefore real-analytic functions of $z$ on the interval $8(b+2)|z|<1$, the left one because $|Z_nT_n(b,1)|\le(8(b+2))^n$. It suffices to prove the identity near $z=0$.

\emph{The product formula.} Let $\tilde p(u)=1-12u+32u^2$ and, for small complex $u_1,u_2$,
\[
\tilde E=1-32u_1u_2,\qquad R_1=\frac{u_1\,\tilde p(u_2)}{\tilde E^2},\qquad R_2=\frac{u_2\,\tilde p(u_1)}{\tilde E^2}.
\]
Then
\begin{equation}\label{eq:WZ}
\sum_{n=0}^\infty Z_n\sum_{i=0}^n\binom ni^2R_1^{\,i}R_2^{\,n-i}=\tilde E\;\mathsf G(u_1)\,\mathsf G(u_2).
\end{equation}
This is the case of the Zagier numbers of \cite[Theorem~1]{WZ12}; the proof is the one of Lemma~\ref{l:product}. A substitution of \eqref{eq:Zgf} into the Gauss equation with $s=\frac12$ gives $\mathcal L_u\mathsf G=4\mathsf G$ for $\mathcal L_u=\frac{\dd}{\dd u}u\,\tilde p(u)\frac{\dd}{\dd u}+32u$, the analogue of \eqref{eq:operator} is
\[
\tilde E\,(\mathcal L_{u_1}-\mathcal L_{u_2})\,\frac{h(R_1,R_2)}{\tilde E}=\frac{\tilde p(u_1)\tilde p(u_2)-16u_1u_2}{\tilde E^2}\,\Bigl(R_1h_{11}+h_1-R_2h_{22}-h_2\Bigr),
\]
for every holomorphic function $h$ near the origin; both sides are second-order differential operators in $h$, and the identity is verified on the six monomials of degree at most two (Section~\ref{s:code}). The map $(u_1,u_2)\mapsto(R_1,R_2)$ has the identity as linear part at the origin, so that $\tilde E\,\mathsf G(u_1)\mathsf G(u_2)=h(R_1,R_2)$ for a holomorphic function $h=\sum h_{i,j}R_1^iR_2^j$. For this $h$ the left side is $\tilde E\,(4-4)\,\mathsf G(u_1)\mathsf G(u_2)=0$, and the first factor on the right is $1$ at the origin; hence $R_1h_{11}+h_1-R_2h_{22}-h_2=0$, that is, $(i+1)^2h_{i+1,j}=(j+1)^2h_{i,j+1}$ for all $i,j\ge0$. For $u_2=0$ one has $R_2=0$, $R_1=u_1$ and $\tilde E=1$, so that $h_{i,0}=Z_i$. The unique solution of the recursion with these initial values is $h_{i,j}=\binom{i+j}i^2Z_{i+j}$, which is \eqref{eq:WZ}.

\emph{The substitution.} For small real $z$ choose $u_1,u_2$ with $R_1+R_2=bz$ and $R_1-R_2=z\sqrt{b^2-4}$, which is possible because $(u_1,u_2)\mapsto(R_1,R_2)$ is invertible near the origin. Then $R_1R_2=z^2$, and the inner sum of \eqref{eq:WZ} is $T_n(R_1+R_2,R_1R_2)=z^nT_n(b,1)$, as in the proof of Lemma~\ref{l:product}. Put
\[
\alpha_j=\frac{4u_j}{1-4u_j}\quad(j=1,2),\qquad D=1+\alpha_1+\alpha_2-\alpha_1\alpha_2 .
\]
The following identities between rational functions of $u_1,u_2$ are verified by direct computation (Section~\ref{s:code}): with $a=4(R_1-R_2)$ and $bz=R_1+R_2$,
\begin{gather*}
a=\frac{\alpha_1-\alpha_2}{D},\qquad 1-16bz+4a^2=\Bigl(1-\frac{2(\alpha_1+\alpha_2)}{D}\Bigr)^2,\qquad \tilde E\,(1+\alpha_1)(1+\alpha_2)=D,\\
\text{and, with }\ \omega=\frac{\alpha_1+\alpha_2}{D},\ \ \sT=\frac{1+\alpha_1\alpha_2}{D}:\qquad \sT^2=\sH-a^2,\qquad D^2\sH=(1+\alpha_1^2)(1+\alpha_2^2),\\
\frac{\omega\sT+\omega'a}{\sH}=\frac{2\alpha_1}{1+\alpha_1^2},\qquad \frac{\omega\sT-\omega'a}{\sH}=\frac{2\alpha_2}{1+\alpha_2^2}.
\end{gather*}
For small $z$ the quantities $\delta=1-2\omega$ and $\sT$ so defined are close to $1$, hence they are the positive roots of \eqref{eq:fold}. By \eqref{eq:Zgf}, $\mathsf G(u_j)=(1+\alpha_j)\Fh{1/2}(\alpha_j^2)$, and the quadratic transformation \cite[\S15.8(iii)]{DLMF}
\begin{equation}\label{eq:quad1}
F\Bigl(\frac{4v}{(1+v)^2}\Bigr)=\sqrt{1+v}\;\Fh{1/2}(v)\qquad(|v|<1)
\end{equation}
with $v=\alpha_j^2$ gives $\mathsf G(u_j)=(1+\alpha_j)(1+\alpha_j^2)^{-1/2}F\bigl(4\alpha_j^2/(1+\alpha_j^2)^2\bigr)$. Therefore
\[
\tilde E\,\mathsf G(u_1)\mathsf G(u_2)=\frac{D}{\sqrt{(1+\alpha_1^2)(1+\alpha_2^2)}}\,F(y)F(x)=\sH^{-1/2}F(x)F(y),
\]
which is \eqref{eq:foldid} near $z=0$.
\end{proof}

\section{Modular equations on \texorpdfstring{$X_0(2)$}{X0(2)} and the twenty-one certificates}\label{s:modular}
The two numbers $x$ and $y$ of Lemma~\ref{l:fold} at $z=1/m$ are values of one modular function at two points of the imaginary axis whose quotient is an odd prime; the same holds for $x$ and $1-y$ with a second prime. This section explains how these two facts, which are polynomial identities, produce the constant $C$.

\subsection{A modular function and its derivative}\label{ss:f}
For $\tau$ in the upper half-plane and $q=\ee^{2\pi\ii\tau}$ let
\begin{equation}\label{eq:U}
\sU(\tau)=\frac{\eta(\tau)^{24}}{\eta(2\tau)^{24}}=q^{-1}\prod_{j\ge1,\ j\text{ odd}}(1-q^j)^{24},\qquad \sff(\tau)=\frac{64}{64+\sU(\tau)}.
\end{equation}
The function $\sU$ is invariant under $\Gamma_0(2)$, holomorphic in the upper half-plane, has a simple pole at the cusp $\infty$ and vanishes at the cusp $0$, since $\sU(-1/(2\tau))=2^{12}/\sU(\tau)$; it is a coordinate on the curve $X_0(2)$ of genus zero. It has integer $q$-coefficients.

\begin{lemma}\label{l:dq}
On the positive imaginary axis $\sff$ takes values in $(0,1)$ and
\begin{equation}\label{eq:dq}
q\,\frac{\dd\sff}{\dd q}=\sff\,(1-\sff)\,F(\sff)^2 .
\end{equation}
The function $T\mapsto\sff(\ii T)$ is a decreasing bijection from $(0,\infty)$ onto $(0,1)$.
\end{lemma}
\begin{proof}
Let $\lambda=\vartheta_2(\tau)^4/\vartheta_3(\tau)^4$ be the modular lambda function, with theta nome $\ee^{\pi\ii\tau}$. Jacobi's identity $\vartheta_3^4=\vartheta_2^4+\vartheta_4^4$ gives $1-\lambda=\vartheta_4^4/\vartheta_3^4$, and the formulas $\vartheta_2=2\eta(2\tau)^2/\eta(\tau)$ and $\vartheta_2\vartheta_3\vartheta_4=2\eta(\tau)^3$ \cite[\S\S20.4, 20.7, 23.15]{DLMF} give $(1-\lambda)/\lambda^2=(\vartheta_2\vartheta_3\vartheta_4)^4/\vartheta_2^{12}=\eta(\tau)^{24}/(256\,\eta(2\tau)^{24})$, that is
\[
\sU=\frac{256\,(1-\lambda)}{\lambda^2},\qquad \sff=\frac{\lambda^2}{(2-\lambda)^2},
\]
and on the imaginary axis $\lambda\in(0,1)$ and $\tau=\ii\,\Fh{1/2}(1-\lambda)/\Fh{1/2}(\lambda)$ \cite[\S\S19.5, 20.9]{DLMF}. Differentiating the last formula with respect to $\lambda$ and using Lemma~\ref{l:wronskian} with $s=\frac12$ gives $\dd\tau/\dd\lambda=-\ii/(\pi\lambda(1-\lambda)\Fh{1/2}(\lambda)^2)$, that is $q\,\dd\lambda/\dd q=\frac12\lambda(1-\lambda)\Fh{1/2}(\lambda)^2$. Since $\dd\sff/\dd\lambda=4\lambda/(2-\lambda)^3$ and $1-\sff=4(1-\lambda)/(2-\lambda)^2$, formula \eqref{eq:dq} follows from the second quadratic transformation \cite[\S15.8(iii)]{DLMF}
\begin{equation}\label{eq:quad2}
F\Bigl(\frac{\lambda^2}{(2-\lambda)^2}\Bigr)=\sqrt{1-\tfrac\lambda2}\;\Fh{1/2}(\lambda)\qquad(0\le\lambda<1).
\end{equation}
By \eqref{eq:dq}, $\sff$ increases with $q\in(0,1)$; it tends to $0$ as $q\to0$, where $\sU\to\infty$, and to $1$ as $T\to0$, where $\lambda\to1$.
\end{proof}

\subsection{Modular equations and the choice of the branch}\label{ss:Phi}
For an odd prime $p$ let
\begin{equation}\label{eq:Phip}
\Phi_p(\sU(\tau),V)=\bigl(V-\sU(p\tau)\bigr)\prod_{j=0}^{p-1}\Bigl(V-\sU\Bigl(\frac{\tau+j}{p}\Bigr)\Bigr).
\end{equation}
The $p+1$ matrices $\bigl(\begin{smallmatrix}p&0\\0&1\end{smallmatrix}\bigr)$ and $\bigl(\begin{smallmatrix}1&j\\0&p\end{smallmatrix}\bigr)$ represent the classes of integral matrices of determinant $p$ modulo left multiplication by $\Gamma_0(2)$: multiplying one of them on the right by an element of $\Gamma_0(2)$ and reducing on the left to upper triangular form gives another one, and the reducing matrix lies in $\Gamma_0(2)$ because $p$ is odd. Hence the coefficients of \eqref{eq:Phip} with respect to $V$ are invariant under $\Gamma_0(2)$ and holomorphic in the upper half-plane. Each of the matrices maps the cusp $0$ to a cusp equivalent to $0$, where $\sU$ vanishes, so the coefficients are bounded there; at $\infty$ the factor $\sU(p\tau)$ has a pole of order $p$ in $q$ and each of the other $p$ factors a pole of order $1/p$. Consequently every coefficient is a polynomial in $\sU$ of degree at most $p+1$, and $\Phi_p(U,V)\in\Z[U,V]$ is monic of degree $p+1$ in $V$. Write
\begin{equation}\label{eq:Pp}
P_p(X,Y)=(XY)^{p+1}\,\Phi_p\Bigl(\frac{64(1-X)}{X},\ \frac{64(1-Y)}{Y}\Bigr),
\end{equation}
so that $P_p(\sff(\tau),\sff(\tau'))=0$ whenever $\sU(\tau')$ is a root of $\Phi_p(\sU(\tau),\cdot)$.

\begin{lemma}[Choice of the branch]\label{l:branch}
Let $x=\sff(\ii T)$ with $T>0$, and let $Y_0\in(x,1)$ be a simple root of the polynomial $P_p(x,\,\cdot\,)$. Then $Y_0=\sff(\ii T/p)$.
\end{lemma}
\begin{proof}
The roots of $P_p(x,\cdot)$ in $(0,1)$ correspond to the positive roots $V=64(1-Y)/Y$ of $\Phi_p(\sU(\ii T),\cdot)$, with multiplicities. These roots are $\sU(\ii pT)$, $\sU(\ii T/p)$ and the numbers $\sU((\ii T+j)/p)$ for $1\le j\le p-1$. Since $\sU$ has real $q$-coefficients, the values for $j$ and $p-j$ are complex conjugate, and $j\ne p-j$; a real value among them is therefore a multiple root. Hence a simple root in $(0,1)$ is $\sff(\ii pT)$ or $\sff(\ii T/p)$, and $\sff(\ii pT)<\sff(\ii T)=x$ by Lemma~\ref{l:dq}.
\end{proof}

Let $Y(X)$ be the branch of the algebraic function defined by $P_p(X,Y)=0$ through a point $(x,Y_0)$ as in Lemma~\ref{l:branch}. By the lemma and by continuity, $Y(\sff(\ii T'))=\sff(\ii T'/p)$ for $T'$ near $T$. Let $\mathsf M(X)=F(Y(X))/F(X)$. Dividing \eqref{eq:dq} at $\ii T'/p$, where the nome is $q^{1/p}$, by \eqref{eq:dq} at $\ii T'$ gives the first of the following formulas, and its logarithmic derivative the second:
\begin{align}
\mathsf M^2&=p\,Y'\,\frac{X(1-X)}{Y(1-Y)},\label{eq:m2}\\
\frac{2\,\mathsf M'}{\mathsf M}&=\frac{Y''}{Y'}+\frac{1-2X}{X(1-X)}-Y'\,\frac{1-2Y}{Y(1-Y)}.\label{eq:mu}
\end{align}
In particular $Y'>0$. Thus the multiplier $F(Y_0)/F(x)$ and its logarithmic derivative are determined by the first two derivatives of the branch at $x$, which are rational functions of $x$, $Y_0$ and the partial derivatives of $P_p$.

\subsection{The criterion}\label{ss:crit}
Fix a row $(d,e,b,m)$ with $b>2$ and $8(b+2)<|m|$, let $x,y,\sH$ be the numbers \eqref{eq:fold} at $z=1/m$, and let $\vartheta=z\,\dd/\dd z$ act on the functions \eqref{eq:fold} of $z$ before the substitution $z=1/m$. Put
\begin{equation}\label{eq:ABCz}
\mathsf A=e-\frac{d\,\vartheta\sH}{2\,\sH},\qquad \mathsf B=d\,\vartheta x,\qquad \mathsf C=d\,\vartheta y .
\end{equation}

\begin{lemma}[Criterion]\label{l:crit}
Suppose that $0<x<\min(y,1-y)$, and that for two odd primes $N_1,N_2$ the number $y$ is a simple root of $P_{N_1}(x,\cdot)$ and $1-y$ a simple root of $P_{N_2}(x,\cdot)$. Let $Y_1$ and $Y_2$ be the corresponding branches through $(x,y)$ and $(x,1-y)$, and for $i=1,2$ let $r_i=Y_i'(x)$, let $\mathsf M_i$ be the multiplier \eqref{eq:m2} at $x$ and $\mu_i$ half of the right-hand side of \eqref{eq:mu} at $x$. Put
\begin{equation}\label{eq:K}
K=\frac{\mathsf B+\mathsf C/r_1}{1/r_1+1/r_2}.
\end{equation}
If
\begin{equation}\label{eq:cond}
\mathsf A+\frac{\mathsf C\,\mu_1}{r_1}=K\Bigl(\frac{\mu_1}{r_1}+\frac{\mu_2}{r_2}\Bigr),
\end{equation}
then
\begin{equation}\label{eq:concl}
\pi\sum_{n=0}^{\infty}(dn+e)\,Z_n\,\frac{T_n(b,1)}{m^n}=\frac{K}{\sqrt{2\sH}\;\mathsf M_2\;y(1-y)},\qquad \mathsf M_2=\sqrt{N_2\,r_2\,\frac{x(1-x)}{y(1-y)}}.
\end{equation}
\end{lemma}
\begin{proof}
By Lemmas~\ref{l:dq} and~\ref{l:branch}, $x=\sff(\ii T)$, $y=\sff(\ii T/N_1)$ and $1-y=\sff(\ii T/N_2)$ for some $T>0$, and $\mathsf M_1=F(y)/F(x)$, $\mathsf M_2=F(1-y)/F(x)$ are positive. Let $\ell=F'/F$. The definition of $\mathsf M_i$ gives $\mu_i=\mathsf M_i'/\mathsf M_i=r_i\,\ell(Y_i(x))-\ell(x)$, that is
\[
r_1\,\ell(y)=\ell(x)+\mu_1,\qquad r_2\,\ell(1-y)=\ell(x)+\mu_2 .
\]
The series \eqref{eq:foldid} may be differentiated term by term, and applying $e+d\vartheta$ to it at $z=1/m$ gives
\[
\sum_{n=0}^{\infty}(dn+e)\,Z_n\,\frac{T_n(b,1)}{m^n}=\sH^{-1/2}F(x)F(y)\,\bigl(\mathsf A+\mathsf B\,\ell(x)+\mathsf C\,\ell(y)\bigr).
\]
Eliminating $\ell(x)=r_1\ell(y)-\mu_1$ and $\ell(1-y)=(r_1\ell(y)-\mu_1+\mu_2)/r_2$, one finds that $\mathsf A+\mathsf B\ell(x)+\mathsf C\ell(y)=K\,(\ell(y)+\ell(1-y))$ if and only if $K(1+r_1/r_2)=\mathsf Br_1+\mathsf C$ and $\mathsf A-\mathsf B\mu_1=K(\mu_2-\mu_1)/r_2$. The first condition is the definition \eqref{eq:K}, and with it the second is equivalent to \eqref{eq:cond}, because $(K-\mathsf C)/r_1=\mathsf B-K/r_2$. Finally, by Lemma~\ref{l:wronskian} with $s=\frac14$,
\[
F(x)F(y)\bigl(\ell(y)+\ell(1-y)\bigr)=\frac{F(x)}{F(1-y)}\bigl(F'(y)F(1-y)+F(y)F'(1-y)\bigr)=\frac1{\mathsf M_2}\cdot\frac{\sin(\pi/4)}{\pi\,y(1-y)},
\]
and $\sin(\pi/4)\,\sH^{-1/2}=(2\sH)^{-1/2}$.
\end{proof}

The condition \eqref{eq:cond} expresses that the weight $dn+e$ is the one for which the transcendental quantity $\ell(y)$ drops out apart from the combination $\ell(y)+\ell(1-y)$. It is a single linear condition on $e/d$; the content of Theorem~\ref{t:C} is that it holds for Sun's weights and that the right-hand side of \eqref{eq:concl} is Sun's constant.

\subsection{Proof of Theorem~\ref{t:C}}\label{ss:proofC}
\begin{proof}
For each of the twenty-one rows the hypotheses of Lemma~\ref{l:crit} and the value of the right-hand side of \eqref{eq:concl} are verified by a finite computation with algebraic numbers. It has two parts.

\emph{The six modular equations.} The degrees that occur are $p\in\{3,5,7,13,17,19\}$. Let $\mathsf h=q\,\sU=\prod_{j\text{ odd}}(1-q^j)^{24}$. For $1\le i\le p$ the sum of the $i$-th powers of the $p$ roots $\sU((\tau+j)/p)$ is $p\sum_{l\ge-1}[q^{pl+i}]\mathsf h^i\cdot q^{l}$, by the orthogonality of the $p$-th roots of unity; Newton's identities give the elementary symmetric functions $E_k$ of these roots modulo $q^{p+1}$, and the coefficient of $V^{p+1-k}$ in \eqref{eq:Phip} is $(-1)^k(E_k+\sU(p\tau)E_{k-1})$ with $\sU(p\tau)=q^{-p}-24+O(q^p)$. Its terms of nonpositive degree in $q$ determine a polynomial in $\sU$ of degree at most $p+1$, by subtracting successively multiples of $\sU^{p+1},\dots,\sU^0$, and by Section~\ref{ss:Phi} this polynomial is the coefficient. All operations are on integers. The six polynomials were computed in this way and, independently, from the traces of powers by means of the Faber polynomials of $\sU$; the two results agree.

\emph{The rows.} Let $z=1/m$. All quantities \eqref{eq:fold} and their $\vartheta$-derivatives lie in the field generated over $\Q$ by $\delta$ and $a\sT$, in which $(a\sT)^2$ is rational and $a\sT$ has the sign of $z$. For $(p,Y_0)=(N_1,y)$ and $(N_2,1-y)$ the Taylor coefficients $a_{kl}$ of $P_p(x+h_1,Y_0+h_2)$ of total degree at most two are computed; one checks $a_{00}=0$ and $a_{10}a_{01}\ne0$, so that $Y_0$ is a simple root and
\[
Y'=-\frac{a_{10}}{a_{01}},\qquad Y''=-\frac{2\,(a_{20}+a_{11}Y'+a_{02}Y'^2)}{a_{01}} ,
\]
and $\mathsf M_i^2$ and $\mu_i$ follow from \eqref{eq:m2} and \eqref{eq:mu}. In all twenty-one cases the computation gives $8(b+2)<|m|$, $0<x<\min(y,1-y)$, $r_1,r_2,K,\mathsf M_2^2>0$, and the two identities
\[
(\mathsf Ar_1+\mathsf C\mu_1)\,r_2-K\,(\mu_1r_2+\mu_2r_1)=0,\qquad K^2-2\,\sH\,C^2\,\mathsf M_2^2\,y^2(1-y)^2=0
\]
in the field, with $C$ the constant of Table~\ref{tab:Z}. The inequalities are decided by enclosing each square root between consecutive multiples of $10^{-100}$. Lemma~\ref{l:crit} applies, and since $K$, $\mathsf M_2$ and $C$ are positive, the right-hand side of \eqref{eq:concl} is $C$.
\end{proof}

For the row (5.21), where $(d,e,b,m)=(62985,11363,5474,-394272)$ and $(N_1,N_2)=(5,19)$, some of the intermediate values are
\begin{gather*}
\delta=\frac{13\sqrt{10}}{37},\qquad \sH=\frac{3059}{2738},\qquad \mathsf A=\frac{7616353}{966},\\
x,\,y=\frac12-\frac{693121\sqrt{10}}{4432491}\mp\frac{3638\sqrt5}{1477497},\\
r_1=r_2=\frac{456848784993928330977+323040873846041776528\sqrt2}{4173281},\\
\mathsf M_2^2=\frac{7923-5168\sqrt2}{161},\qquad K=\frac{5343505316\sqrt5}{31027437}+\frac{15113715377\sqrt{10}}{124109748},
\end{gather*}
and the square of the right-hand side of \eqref{eq:concl} is $586602810=10\cdot7659^2$. In this row the two slopes coincide although the two correspondences have different degrees and different second arguments. As an independent safeguard, the program of Section~\ref{s:code} confirms numerically, to thirty digits, that $y=\sff(\ii T/N_1)$ and $1-y=\sff(\ii T/N_2)$ for the number $T$ with $\sff(\ii T)=x$, that \eqref{eq:cond} holds and that \eqref{eq:concl} gives $C$, in all twenty-one rows.

\begin{table}[ht]
\centering
\caption{The series of \cite[Section~5]{Sun20} with Zagier numbers, in the normalisation \eqref{eq:shape} with $K_n=Z_n$. The degrees $(N_1,N_2)$ are those of Lemma~\ref{l:crit}; the last column gives the table, the row and the factor $h$ of the corresponding entry of \cite{WY22} (Proposition~\ref{p:54}).}\label{tab:Z}
\smallskip
\footnotesize\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.07}
\begin{tabular}{@{}lrrrrrlcc@{}}
\toprule
\cite{Sun20}&$d$&$e$&$b$&$c$&$m$&$C$&$(N_1,N_2)$&\cite{WY22}\\
\midrule
$(5.1)$&$5$&$1$&$1$&$1$&$32$&$8(2+\sqrt{5})/3$&--&$(7,1,3)$\\
$(5.2)$&$21$&$5$&$1$&$16$&$-252$&$6\sqrt{7}$&--&$(7,4,1)$\\
$(5.3)$&$3$&$1$&$1$&$-2$&$36$&$3$&--&$(7,2,1)$\\
$(5.4)$&$1$&$0$&$14$&$1$&$192$&$8/3$&$(3,3)$&$(7,3,3)$\\
$(5.5)$&$30$&$11$&$14$&$1$&$-192$&$12$&$(3,5)$&$(7,5,1)$\\
$(5.6)$&$15$&$1$&$22$&$1$&$480$&$6\sqrt{10}$&$(3,5)$&$(7,6,1)$\\
$(5.7)$&$7$&$2$&$26$&$1$&$-672$&$2\sqrt{21}/3$&$(3,7)$&$(7,8,3)$\\
$(5.8)$&$21$&$2$&$34$&$1$&$1152$&$18$&$(3,7)$&$(7,9,1)$\\
$(5.9)$&$30$&$-7$&$62$&$1$&$640$&$160$&$(5,3)$&$(7,7,1)$\\
$(5.10)$&$195$&$34$&$98$&$1$&$-9600$&$80$&$(3,13)$&$(7,14,1)$\\
$(5.11)$&$195$&$22$&$106$&$1$&$11232$&$27\sqrt{13}$&$(3,13)$&$(7,15,1)$\\
$(5.12)$&$42$&$17$&$142$&$1$&$-1440$&$33\sqrt{5}/5$&$(5,7)$&$(7,11,5)$\\
$(5.13)$&$2$&$-1$&$194$&$1$&$1792$&$56/3$&$(7,3)$&$(7,10,3)$\\
$(5.14)$&$1785$&$254$&$194$&$1$&$-37632$&$672$&$(3,17)$&$(7,17,1)$\\
$(5.15)$&$210$&$23$&$202$&$1$&$40800$&$15\sqrt{34}$&$(3,17)$&$(7,18,1)$\\
$(5.16)$&$210$&$-1$&$254$&$1$&$4608$&$288$&$(5,7)$&$(7,12,1)$\\
$(5.17)$&$21$&$-5$&$502$&$1$&$5600$&$105\sqrt{2}/2$&$(7,5)$&$(7,13,2)$\\
$(5.18)$&$7410$&$1849$&$1154$&$1$&$-36992$&$2992$&$(5,13)$&$(7,20,1)$\\
$(5.19)$&$1326$&$101$&$1442$&$1$&$57760$&$2014\sqrt{5}/5$&$(5,13)$&$(7,21,5)$\\
$(5.20)$&$78$&$-131$&$2498$&$1$&$20800$&$2600$&$(13,3)$&$(7,16,1)$\\
$(5.21)$&$62985$&$11363$&$5474$&$1$&$-394272$&$7659\sqrt{10}$&$(5,19)$&$\ast$\\
$(5.22)$&$358530$&$33883$&$6082$&$1$&$486720$&$176280$&$(5,19)$&$(7,24,1)$\\
$(5.23)$&$510$&$-1523$&$9602$&$1$&$78400$&$33320$&$(17,3)$&$(7,19,1)$\\
$(5.24)$&$570$&$-457$&$10402$&$1$&$93600$&$1590\sqrt{13}$&$(13,5)$&$(7,22,1)$\\
\bottomrule
\end{tabular}
\end{table}

\section{The fifty-four evaluations and their normalisation}\label{s:54}
Sections~5--9 of \cite{Sun20} contain fifty-four series of the shape \eqref{eq:shape}. They are collected in Tables~\ref{tab:Z} and~\ref{tab:FG} in a uniform normalisation: $(d,e)$ are coprime integers with $d>0$, and the five sequences are, in the order of Sun's sections,
\[
Z_n,\qquad f_n,\qquad g_n,\qquad \beta_n=\sum_{k=0}^n\binom nk^2\binom{n+k}k,\qquad w_n=\sum_{k=0}^{\lfloor n/3\rfloor}(-1)^k\,3^{\,n-3k}\binom n{3k}\frac{(3k)!}{k!^3},
\]
where $w_n$ is the constant term of $(3-X-Y-(XY)^{-1})^n$ and satisfies $(n+1)^2w_{n+1}=(9n(n+1)+3)w_n-27n^2w_{n-1}$.

\begin{proposition}\label{p:54}
All fifty-four rows of Tables~\textup{\ref{tab:Z}} and~\textup{\ref{tab:FG}} satisfy \eqref{eq:shape} with the sequence of their section. Every series except \textup{(7.1)} converges absolutely, with terms bounded by a geometric sequence of ratio less than one.
\end{proposition}
\begin{proof}
The rows form three groups. The twenty-one rows (5.4)--(5.24) are Theorem~\ref{t:C}. The twenty-four rows of Sections~6 and~7 are members of the families of Theorem~\ref{t:B}, by Proposition~\ref{p:sun24}. The remaining nine rows, (5.1)--(5.3), (8.1) and (9.1)--(9.5), are entries of Tables~7, 6 and~5 of \cite{WY22}, whose sequences are $Z_n$, $\beta_n$ and $(-1)^nw_n$; by \cite[Theorem~1]{WY22} the identity \eqref{eq:WY} holds for these entries with $u_n(t_0)$ replaced by the respective sequence. The conversion is the following, and it applies to every row whose last column is a triple $(i,r,h)$: with $\varsigma=-1$ for Section~9 and $\varsigma=1$ otherwise, the entry in row $r$ of Table $i$ of \cite{WY22} is
\[
(A,B,X,Y,C_{\mathrm{WY}})=\Bigl(hd,\ he,\ \varsigma\,\frac bm,\ \frac c{b^2},\ hC\Bigr),
\]
and \eqref{eq:shape} follows from $X^nT_n(1,Y)=\varsigma^nT_n(b,c)/m^n$ after division by $h$. For example, (5.7) corresponds to $(X,Y)=(-\frac{13}{336},\frac1{676})$ with weight $21n+6$, and (9.3) to $X=-\frac{22}{243}$, $Y=-\frac1{968}$, $(A,B)=(76,8)$ and $C_{\mathrm{WY}}=81\sqrt3$.

For the convergence, $|T_n(b,c)|\le\rho^n$ with $\rho=|b|+2\sqrt c$ if $c>0$ and $\rho=\sqrt{b^2-4c}$ if $c<0$, by \eqref{eq:Tavg}, and the five sequences are bounded by $a^n$ with $a=8,8,9,12,\sqrt{27}$ respectively: the first three are moments of random variables with values in $[0,8]$, $[-1,8]$ and $[0,9]$; for the fourth, $\binom{n+k}k\le2^{n+k}$ gives $\beta_n\le(6+4\sqrt2)^n$; and $|3-X-Y-(XY)^{-1}|^2\le27$ on the torus, because the real part of $X+Y+(XY)^{-1}$ is at least $-\frac32$ and its modulus at most $3$. In all rows except (7.1) one finds $a\rho<|m|$. The row (7.1) is treated in Remark~\ref{r:71}.
\end{proof}

\begin{table}[ht]
\centering
\caption{The series of \cite[Sections~6--9]{Sun20} with $f_n$, $g_n$, $\beta_n$ and $w_n$, in the normalisation \eqref{eq:shape}. The last column gives the table, the row and the factor $h$ of the corresponding entry of \cite{WY22}.}\label{tab:FG}
\smallskip
\footnotesize\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}lrrrrrlc@{}}
\toprule
\cite{Sun20}&$d$&$e$&$b$&$c$&$m$&$C$&\cite{WY22}\\
\midrule
$(6.1)$&$3$&$1$&$4$&$-2$&$-48$&$4\sqrt{2}/3$&$(2,1,3)$\\
$(6.2)$&$99$&$23$&$8$&$-2$&$-288$&$39\sqrt{2}$&$(2,2,1)$\\
$(6.3)$&$105$&$17$&$8$&$1$&$480$&$92\sqrt{5}/3$&$(2,3,3)$\\
$(6.4)$&$45$&$-2$&$47$&$1$&$441$&$483\sqrt{5}/4$&$(2,4,4)$\\
$(6.5)$&$165$&$46$&$194$&$1$&$-2352$&$112\sqrt{5}/3$&$(2,5,3)$\\
$(6.6)$&$42$&$5$&$482$&$1$&$11616$&$374\sqrt{2}/15$&$(2,6,15)$\\
$(6.7)$&$990$&$31$&$898$&$1$&$11200$&$680\sqrt{7}$&$(2,7,1)$\\
$(6.8)$&$585$&$172$&$1454$&$1$&$-13552$&$110\sqrt{7}$&$(2,8,1)$\\
$(6.9)$&$90$&$11$&$2114$&$1$&$101568$&$92\sqrt{15}/7$&$(2,9,7)$\\
$(6.10)$&$94185$&$17014$&$2302$&$1$&$-105984$&$8520\sqrt{23}$&$(2,11,1)$\\
$(6.11)$&$5355$&$1381$&$4354$&$1$&$-61952$&$968\sqrt{7}$&$(2,12,1)$\\
$(6.12)$&$210$&$23$&$16898$&$1$&$475904$&$2912\sqrt{231}/297$&$(2,13,297)$\\
\midrule
$(7.1)$&$8$&$3$&$7$&$-8$&$-81$&$9\sqrt{3}/4$&$(3,1,4)$\\
$(7.2)$&$4$&$1$&$31$&$-32$&$-1089$&$33/16$&$(3,2,16)$\\
$(7.3)$&$7$&$-1$&$52$&$1$&$540$&$30\sqrt{3}$&$(3,3,1)$\\
$(7.4)$&$20$&$3$&$65$&$64$&$3969$&$63\sqrt{3}/8$&$(3,4,8)$\\
$(7.5)$&$280$&$93$&$178$&$1$&$-1980$&$20\sqrt{33}$&$(3,5,1)$\\
$(7.6)$&$176$&$15$&$502$&$1$&$12600$&$25\sqrt{42}$&$(3,6,1)$\\
$(7.7)$&$560$&$-23$&$970$&$1$&$13068$&$693\sqrt{3}$&$(3,7,1)$\\
$(7.8)$&$12880$&$1353$&$2158$&$1$&$105840$&$4410\sqrt{3}$&$(3,8,1)$\\
$(7.9)$&$299$&$59$&$2252$&$1$&$-101430$&$735\sqrt{115}/64$&$\ast$\\
$(7.10)$&$385$&$118$&$4048$&$1$&$-53550$&$2415\sqrt{17}/64$&$(3,11,64)$\\
$(7.11)$&$385$&$-114$&$10582$&$1$&$114264$&$15939\sqrt{3}/16$&$(3,9,16)$\\
$(7.12)$&$16016$&$1273$&$17498$&$1$&$510300$&$14175\sqrt{3}/2$&$(3,12,2)$\\
\midrule
$(8.1)$&$145$&$9$&$52$&$1$&$900$&$285$&$(6,1,1)$\\
\midrule
$(9.1)$&$13$&$3$&$14$&$-1$&$100$&$30\sqrt{2}$&$(5,2,1)$\\
$(9.2)$&$14$&$5$&$18$&$1$&$108$&$27\sqrt{3}$&$(5,3,1)$\\
$(9.3)$&$19$&$2$&$44$&$-2$&$486$&$81\sqrt{3}/4$&$(5,4,4)$\\
$(9.4)$&$91$&$32$&$52$&$1$&$-675$&$45\sqrt{3}/2$&$(5,6,2)$\\
$(9.5)$&$182$&$37$&$110$&$1$&$756$&$315\sqrt{3}$&$(5,5,1)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[The lower limit in (5.1)]\label{r:51}
In \cite{Sun20} the series (5.1) is printed with the summation starting at $k=1$. The identity $\sum_n(5n+1)Z_nT_n(1,1)/32^n=8(2+\sqrt5)/(3\pi)$ holds with the summation starting at $n=0$, as in the first row of Table~7 of \cite{WY22}; the term with $n=0$ is $1$, so the sum from $n=1$ is $8(2+\sqrt5)/(3\pi)-1$.
\end{remark}

Two rows of the tables carry an asterisk instead of a reference to \cite{WY22}.

\begin{proposition}[Two printed coordinates]\label{p:misprints}
In the arXiv version~$2$ of \cite{WY22}, the entry in row~$23$ of Table~$7$, which carries the weight and the constant of Sun's \textup{(5.21)} and $X=-\frac{2737}{197136}$, is printed with $Y=1/5475^2$, and the entry in row~$10$ of Table~$3$, which carries $64$ times the weight and the constant of \textup{(7.9)} and $X=-\frac{1126}{50715}$, with $Y=1/2262^2$. Sun's series correspond to $Y=1/5474^2$ and $Y=1/2252^2$. Let $\Delta$ denote the sum of the series \eqref{eq:WY} with Sun's value of $Y$ minus the sum with the printed value, for the weights $62985n+11363$ and $299n+59$ respectively. Then
\[
9332172<10^{15}\,\Delta_{5.21}<9332173,\qquad 9773478<10^{15}\,\Delta_{7.9}<9773479 .
\]
In particular the two printed entries do not satisfy \eqref{eq:WY}.
\end{proposition}
\begin{proof}
For $0<Y\le1$ one has $0<T_n(1,Y)\le3^n$, so both series are dominated by $(dn+|e|)\varrho^n$ with $\varrho=3|X|a$, where $a=8$ and $a=9$; in both cases $\varrho<1$. The partial sums with $n<N$ are rational numbers, and the two tails are bounded by $\varrho^N((dN+|e|)/(1-\varrho)+d\varrho/(1-\varrho)^2)$ each. With $N=90$ this gives the stated enclosures (Section~\ref{s:code}). By Corollary~\ref{c:two} the sums with Sun's values of $Y$ are $C/\pi$.
\end{proof}

Thus the two entries are misprints of the second coordinate, and the evaluations \eqref{eq:521} and \eqref{eq:79} are consistent with the method of \cite{WY22}; the proofs given here do not use these two entries. A third discrepancy of the same kind, in an example of a companion series, was noted in Remark~\ref{r:companion5}.

\section{Code and reproducibility}\label{s:code}
The computations referred to in the text are collected in a package archived on Zenodo, \doi{10.5281/zenodo.25640132}, together with the programs of the other papers of this series; the folder of the present paper is \texttt{04\_Binomial\_translation}. It contains two verification programs, the data files from which the tables were typeset, and the programs with which the certificates of Theorem~\ref{t:C} were first verified. The programs require Python~3 with SymPy and mpmath; each ends with the line \texttt{ALL CHECKS PASSED}, and a failed check stops the program with the name of the statement.

\smallskip\noindent
\emph{The program} \texttt{verify\_translation.py} (about fifteen seconds). Block~1 works in exact arithmetic: for the fourteen cores it computes $\gamma$, $z_\pm$ and $t_*$, checks admissibility and the polynomial identity \eqref{eq:key}, locates the entries of Table~\ref{tab:inputs} in the tables of \cite{WY22}, carries out the two interpolations of Section~\ref{ss:WY}, and recomputes Tables~\ref{tab:companions} and~\ref{tab:centred} and the recurrence \eqref{eq:Hrec}. Blocks~2 and~3 are numerical safeguards with thirty digits: the identity \eqref{eq:B} at a real, a central and a non-real value of $t$ for every family, the rate $r(t)$, the centred and the companion series, the asymptotic formula \eqref{eq:asymp}, the product formula \eqref{eq:foldid}, fifty-three of the fifty-four series of Section~\ref{s:54} (all except the conditionally convergent (7.1)), Remark~\ref{r:51} and the two differences of Proposition~\ref{p:misprints}.

\smallskip\noindent
\emph{The program} \texttt{verify\_certificates.py} (two to three minutes). Blocks~4 and~6 verify symbolically the identities between rational functions used in Lemmas~\ref{l:franel}, \ref{l:product}, \ref{l:cubictr}, \ref{l:H} and~\ref{l:fold}, including \eqref{eq:operator} and its analogue for the Zagier numbers. Block~5 carries out the proof of Section~\ref{ss:points} in exact arithmetic in $\Q(\sqrt2,\sqrt3)$: the values of $X$, $\Lambda$, $x$ at $(u_i,v_i)$, the relations \eqref{eq:branches}, the pairs $(s,\nu)$, the coefficients $\cU_i(t)$, $\cW_i(t)$ of Table~\ref{tab:cubic} at three values of $t$, and the final relations of Step~3. Block~7 is the numerical safeguard for Theorem~\ref{t:C} described at the end of Section~\ref{ss:proofC}. Block~8 checks Lemma~\ref{l:slice} for the fourteen rows, Proposition~\ref{p:sun24} and the count of Remark~\ref{r:classes}.

\smallskip\noindent
\emph{The folder} \texttt{original}. The programs \texttt{modular.py} and \texttt{check\_faber.py} compute the six polynomials $\Phi_p$ by the two methods of Section~\ref{ss:proofC}, and \texttt{check\_periods.py} performs the exact verification of the twenty-one rows; these three programs constitute the computational part of the proof of Theorem~\ref{t:C}. The program \texttt{check\_intervals.py} encloses $\pi S-C$ for all fifty-four rows by rational arithmetic, and \texttt{check.py} computes the enclosures of Proposition~\ref{p:misprints} and of Remark~\ref{r:companion5}. The remaining files repeat, in a different implementation, checks that are also contained in the two programs above.

\smallskip\noindent
The statements proved by computation are the following: the entries of Tables~\ref{tab:families}, \ref{tab:companions} and~\ref{tab:centred} as functions of the entries of Table~\ref{tab:inputs}; Proposition~\ref{p:sun24}; the rational-function identities named above; the entries $\cU_i$, $\cW_i$ and $(s,\nu)$ of Table~\ref{tab:cubic}; the hypotheses and the two final identities of Lemma~\ref{l:crit} for the twenty-one rows; and the enclosures of Proposition~\ref{p:misprints}. Everything else is proved in the text.

\section{Provenance statement}\label{s:provenance}
The following statement describes the contributions of the two authors, the use of AI systems and the checks that were carried out.

\smallskip\noindent\emph{Contributions.} V.M. found the translation principle, the fourteen families and the certificates of the third theorem, in two drafts that are merged here. The audit carried out by S.P.M. added the asymptotic estimates that give the domains of convergence, the argument on the branches of the generating functions and the treatment of the real slices.

\smallskip\noindent\emph{Use of AI systems.} V.M. used ChatGPT and Codex (OpenAI) extensively for mathematical exploration, proof development, numerical verification, programming and revision. S.P.M. used Claude (Anthropic) for the independent audit of the arguments, for working out and writing the detailed proofs of the present version, for the verification programs and for the preparation of the manuscript.

\smallskip\noindent\emph{Verification.} The identities and the tables were verified in exact arithmetic by the programs \texttt{verify\_translation.py} and \texttt{verify\_certificates.py}, written during the audit; the programs of the folder \texttt{original} are those with which V.M. first verified the certificates. Every series was compared numerically with its closed form. The authors are responsible for the content.


\begin{thebibliography}{99}
\bibitem{Atlas} \emph{Pi Atlas}, an anonymous public collection of series for $1/\pi$ with notes in Chinese, GitHub repository \href{https://github.com/Ceruicis/reciprocal-of-pi-atlas}{\nolinkurl{Ceruicis/reciprocal-of-pi-atlas}}, notes \texttt{sun\_franel\_zh.md} and \texttt{sun\_zagier\_zh.md}; version of commit \texttt{0ac57ff} of 23~December 2026 (the notes were added to the repository between 20 and 23~December 2026).
\bibitem{BSWZ12} J. M. Borwein, A. Straub, J. Wan and W. Zudilin, \emph{Densities of short uniform random walks}, with an appendix by D.~Zagier, Canad. J. Math. \textbf{64} (2012), no.~5, 961--990. \doi{10.4153/CJM-2011-079-2}.
\bibitem{CWZ13} H. H. Chan, J. Wan and W. Zudilin, \emph{Legendre polynomials and Ramanujan-type series for $1/\pi$}, Israel J. Math. \textbf{194} (2013), no.~1, 183--207. \doi{10.1007/s11856-012-0081-5}.
\bibitem{DLMF} \emph{NIST Digital Library of Mathematical Functions}, F. W. J. Olver, A. B. Olde Daalhuis, D. W. Lozier, B. I. Schneider, R. F. Boisvert, C. W. Clark, B. R. Miller, B. V. Saunders, H. S. Cohl and M. A. McClain, eds., \href{https://dlmf.nist.gov/}{\nolinkurl{dlmf.nist.gov}}.
\bibitem{Fra94} J. Franel, \emph{On a question of Laisant}, L'Interm\'ediaire des Math\'ematiciens \textbf{1} (1894), 45--47.
\bibitem{Sun20} Z.-W. Sun, \emph{New series for powers of $\pi$ and related congruences}, Electron. Res. Arch. \textbf{28} (2020), no.~3, 1273--1342. \doi{10.3934/era.2020070}. Equation numbers refer to \arxiv{1911.05456v10}.
\bibitem{WZ12} J. Wan and W. Zudilin, \emph{Generating functions of Legendre polynomials: a tribute to Fred Brafman}, J. Approx. Theory \textbf{164} (2012), no.~4, 488--503. \doi{10.1016/j.jat.2011.12.001}.
\bibitem{WY22} L. Wang and Y. Yang, \emph{Ramanujan-type $1/\pi$-series from bimodular forms}, Ramanujan J. \textbf{59} (2022), no.~3, 831--882. \doi{10.1007/s11139-021-00532-6}. Tables and rows refer to \arxiv{2003.02572v2}.
\bibitem{Zag09} D. Zagier, \emph{Integral solutions of Ap\'ery-like recurrence equations}, in: Groups and Symmetries, CRM Proc. Lecture Notes \textbf{47}, Amer. Math. Soc., Providence, RI, 2009, pp.~349--366. \doi{10.1090/crmp/047/22}.
\end{thebibliography}
\end{document}